\documentclass[11pt,a4paper]{article}

\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{26,68,99}
\usepackage[colorlinks=true,allcolors=inkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Topological recurrence and approximate equilibria in absorbing games},
  pdfauthor={Dimitris Moustakas},
  pdfsubject={Compact viability, strong recurrence and subgame-perfect equilibria}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\operatorname{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\gr}{\operatorname{Gr}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\wt}{\iota}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textup{doi}\,\nolinkurl{#1}}}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=5pt}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries Topological recurrence and approximate\\[3pt]
   equilibria in absorbing games\par}
  \vspace{.55em}
  {\large Dimitris Moustakas\par}
  \vspace{.35em}
  {\small 15 December 2026\par}
\end{center}

\begin{abstract}
We study weighted correspondences on compact connected metric
spaces with local motions at the boundary of the fixed set.
We give conditions under which a nonconstant transition admits
returns with arbitrarily small total jump length. If every boundary
point can reach the exterior by finitely many local moves, we
obtain an exact uniformly recurrent trajectory of nonconstant
steps.

We apply the result to finite absorbing games in which exactly
one pure action profile continues play with certainty. For each
\(\eps>0\) we construct a periodic \(\eps\)-Nash equilibrium in
independent strategies for arbitrary terminal and perpetual
payoffs. We also obtain a single periodic subgame-perfect
\(\eps\)-equilibrium for all perpetual payoffs that give each
player at most her best payoff from exiting alone. Under this
condition, quitting games admit subgame-perfect equilibrium
payoffs for any finite number of players.
\end{abstract}

\section{Introduction}

In a two-player quitting game, whoever quits first gets \(1\)
and her opponent gets \(0\). If the players quit
together or both wait forever, each gets \(0\).
For \(0<\delta<1\), player~1 quits at date one with probability
\(1-\delta\) and at date three otherwise. Player~2 plans to quit
at date four.

Player~2 can gain \(\delta\) by quitting at date two instead.
She can do no better, since she gets \(0\) whatever she does if
player~1 quits at date one. Player~1 already gets \(1\), so the
profile is a \(\delta\)-Nash equilibrium. Suppose now that play
reaches date two. Player~2 knows that player~1 will wait until
date three. The same change of plan gains her \(1\).

When can the players limit the gain from a deviation to \(\eps\)
even after a history as unlikely as this one? We ask the question
for periodic profiles. The players repeat a finite list of mixed
actions, with fresh independent randomization at each date.
A deviator may use the entire history.

We allow each player several ways to exit. At each date the
players simultaneously pass or attempt an exit. Unanimous passing
keeps the game going, and every other action profile ends the
game with positive probability. Both this probability and the
payoff on success may depend on the entire profile. After a
failed attempt the players face the same game at the next date.
If play never ends, the payoff is \(x\). In an ordinary quitting
game each player has one exit action and every attempt succeeds.

\paragraph{Equilibria.}
If we measure the gain at the outset of the game, no restriction
on payoffs is needed. Theorem~\ref{thm:infinite} gives a periodic
\(\eps\)-Nash equilibrium for every \(\eps>0\). Periodic profiles
also yield a uniform equilibrium payoff (Corollary~\ref{cor:uniform}).

Let \(h_i\) be player \(i\)'s best terminal payoff from exiting
alone. If \(x_i\le h_i\) for every \(i\), we can impose the bound
after every history. The same periodic subgame-perfect
\(\eps\)-equilibrium works for all \(x\) satisfying these
inequalities (Theorem~\ref{thm:spe}\textup{(i)}).

In quitting games, Ashkenazi-Golan, Krasikov, Rainer and
Solan~\cite[Section~2.1]{APS} ask whether subgame-perfect
equilibrium payoffs exist for four or more players when
\(x_i<h_i\) for every \(i\). Corollary~\ref{cor:spepayoff}
gives such a payoff as a limit of payoffs of periodic profiles.

For some games one profile works for every \(x\in\R^n\).
Theorem~\ref{thm:spe}\textup{(ii)} gives one such condition.
Under the hypotheses of Proposition~\ref{prop:tworates} even a
stationary profile suffices. The order of the quantifiers matters.
In Example~\ref{ex:twopayoffs} each \(x\) admits an exact stationary
subgame-perfect equilibrium, yet two vectors differing in just one
coordinate have no common subgame-perfect \(1/10\)-equilibrium.

\paragraph{Closing a period.}
Assign a payoff \(w\) to survival past the current date. Write
\(F(w)\) for the set of Nash equilibrium payoffs of the resulting
one-stage game. Choosing a point of \(F(w)\) amounts to solving
the game one date further back. If we return to \(w\) after
finitely many choices, we have a candidate period.

Cycles of length one abound. Whenever \(w_i\ge h_i\)
for all \(i\), unanimous passing is a one-stage equilibrium and
\(w\in F(w)\). Repeating it forever gives the payoff \(x\),
whatever value of \(w\) justified passing.

Now suppose the proposed period ends play with probability \(q>0\).
If the initial payoff differs from the promised continuation \(w\)
by \(\eta\), the payoff from repeating the period differs from \(w\)
by \(\eta[1+(1-q)+(1-q)^2+\cdots]=\eta/q\). A small \(\eta\) is
of little use if \(q\) is smaller still. We therefore fix the
mixed actions at one date where play has a positive probability
of ending. As we make the error arbitrarily small, this date
keeps \(q\) bounded away from zero.

\paragraph{Recurrence.}
At the boundary of the region where unanimous passing is an
equilibrium, some player is indifferent between passing and a
best unilateral exit. Varying the probability of this exit leaves
her own payoff unchanged and can move the other coordinates.

In the abstract problem \(F\) is a correspondence on a compact
connected metric space \(K\), with fixed set \(W=\{w:w\in F(w)\}\).
We adjoin to its graph a family of continuous motions. A motion
from \(b\in\partial W\) must leave \(b\) without entering
\(\inter W\) and must extend to nearby starting points. We also
assign integer weights to relatively open and closed parts of
each fiber. In the application we use Brouwer degree to count
the solutions of the Nash equations giving payoffs in each part.

Under the hypotheses of Section~\ref{sec:viability},
Theorem~\ref{th:main} gives a nonempty compact set \(S\) in which
one can always move to a different point of \(S\). We call this
property \emph{compact viability}. Suppose first that some boundary
points cannot reach the open exterior \(K\setminus W\) by finitely
many local moves. These points themselves form such a set \(S\).
Otherwise we can follow a whole group of successors from a
boundary point, where the identity may cease to be isolated, to
a point outside \(W\), where the identity is absent. We can then
count the weight returning to each cell of a finite partition.

In this second case the proof also gives an exact trajectory of
nonconstant steps on which every finite block recurs to arbitrary
accuracy with bounded gaps (Theorem~\ref{thm:exact}). The average
distance travelled per step is bounded away from zero on all
sufficiently long intervals. Without access to the exterior,
even a closed relation can have finite total displacement along
every forward trajectory (Example~\ref{ex:trapped}).

In both cases a lower semicontinuous function decreasing strictly
on every nonconstant step could have no minimum on \(S\).
Theorem~\ref{thm:recurrence} uses this observation to find a
single transition \(x_*\to y_*\), \(x_*\ne y_*\), with arbitrarily
accurate returns. Starting at \(y_*\) we can get back to \(x_*\)
using allowed steps and jumps of arbitrarily small \emph{total}
length, even though the number of steps may grow without bound.

For locally connected \(K\) there is a second proof. Suppose a
continuous function \(f\) increases strictly on every nonconstant
transition of \(F\). A maximizer may lie well inside \(W\).
Section~\ref{sec:geometry} locates a point \(b\in\partial W\)
where either \(f\) has a local maximum relative to
\(K\setminus\inter W\) or every neighborhood of \(b\) meets two
distinct components of \(\{f>f(b)\}\) (Theorem~\ref{thm:obstruction}).
In either case a boundary motion precludes strict increase on all
nonconstant steps of the enlarged relation. This suffices for
recurrence (Corollary~\ref{cor:boundaryreturn}).

\paragraph{From recurrence to incentives.}
Even if the conditional probabilities of termination are positive
at every date, their sum may be finite. We call each date's
contribution to this sum its \emph{activity}. When every boundary
point can reach the exterior, any positive Borel activity on moving
transitions exceeds some positive threshold at bounded gaps along
a suitably chosen exact trajectory (Theorem~\ref{thm:borel}).
There is also a probability measure on moving transitions for
which the initial and final states have the same distribution
(Corollary~\ref{cor:occupation}).

Activity may instead be specified for each action. Under compact
viability, continuous maps with open action domains give finite
trajectories of arbitrarily large activity. For nonexpansive maps
we can join successive returns to obtain an infinite trajectory
of divergent activity, allowing each action within an arbitrarily
small distance of its domain. If the chosen action contracts and
the space is complete, we can close one return into a period.

On a finite block we compute two payoffs backwards, one from
following the prescription and one from a best reply.
Theorem~\ref{thm:comparison} bounds their difference for a
suitable choice of block and continuation. Repetition presents
a further difficulty. In Example~\ref{ex:deviation} a player's
gain from passing once tends to zero, while her gain from always
passing tends to \(1/2\).

For \(n\ge2\), let \(D\) consist of those players \(i\) whom
stationary opponents can hold to \(h_i\) or less, up to arbitrary
error, while sometimes attempting exit (see \eqref{eq:Dplayers}).
For ordinary equilibrium, a stationary profile suffices if \(D\)
is empty. If \eqref{eq:Dcondition} holds we use recurrence.
In the remaining case we let one player make rare attempts over
a long block. Her opponents attempt exit only on the last date,
which they are unlikely to reach even if one of them deviates.

For subgame perfection the recurrence argument in
Section~\ref{sec:spe} bounds the probability of termination over
a period from below even under a unilateral deviation. We increase
each one-stage Nash payoff by an amount proportional to the
probability of termination. For each player \(i\) we then construct
a function of continuation payoffs that increases on every
nonconstant step where her opponents pass for certain.

In this construction every boundary point can reach the exterior.
We can therefore take a piece of an exact trajectory and close it
into a period with a single mismatch in the continuation payoffs.
Keep the first step of the trajectory fixed. If an opponent of
\(i\) attempts exit there with positive probability, we already
have a lower bound on the opponents' activity. Otherwise the
function for \(i\) increases there by a fixed amount. Once the
mismatch is small, a decrease of comparable size is needed along
the return, and this requires activity by the opponents.

\paragraph{Related work.}
Solan posed the existence question for ordinary \(\eps\)-equilibria
in quitting games with more than three players
\cite[Problem~251*]{Problem}. Moustakas~\cite{Quitting} gives an
affirmative answer. Otte~\cite[Corollary~5]{Otte} obtains periodic
equilibria with a quantitative bound on the period, allowing several
quitting actions when every attempt ends play.

Solan and Vieille~\cite{SV} studied orbits of one-stage equilibria
in quitting games. Simon~\cite{Simon} related the existence problem
to topological dynamics. Other approaches use correlation
\cite{SVohra}, linear complementarity and public randomization
\cite{SS}, and absorption paths \cite{AKRS}. The boundary alternative
grew out of the component counts in the proofs for quitting games
and stopping games \cite{Quitting,Stopping}.

Our weights are those of the weighted carriers of Conti and
Pejsachowicz~\cite{CP}. Gobbino and Simon~\cite{GS} ask how often
a map on a closed set can be iterated under a boundary condition.
In our setting the correspondence is defined everywhere. The
difficulty is to keep iterating once we discard every step from
a point to itself. For the passage from compact viability to
recurrence we use the barrier construction of Akin and
Wiseman~\cite{AW}.

\section{Compact viability}\label{sec:viability}
\subsection{Weights and boundary motions}

Let \(K\) be a compact connected metric space and let
\(F:K\rightrightarrows K\) have nonempty compact values and closed graph.
A \emph{piece} of a fiber is a relatively open and closed subset of that
fiber. For each \(x\) let \(\mu_x\) be a finitely additive integer weight
on the pieces of \(F(x)\). Write \(\mu_x(U)=\mu_x(F(x)\cap U)\) whenever
the intersection is a piece. Assume local invariance of the weights.
For every open \(U\subset K\) with \(F(x)\cap\partial U=\varnothing\),
\(\mu_z(U)=\mu_x(U)\) for all \(z\) sufficiently close to \(x\).
In particular, the total weight \(m=\mu_x(K)\) is constant. Assume \(m>0\).
Individual pieces may have negative weight.

Put
\[
 W=\{x:x\in F(x)\},\qquad I=\inter_K W,\qquad
 B=\partial_K W,\qquad E=K\setminus I .
\]
Suppose that \(W\) is nonempty and proper. For each \(x\in I\) assume there is an
open neighborhood \(V\subset I\) of \(x\) such that
\begin{equation}\label{eq:isolation}
 F(z)\cap V=\{z\}\quad(z\in V),\qquad \mu_x(\{x\})\ge0.
\end{equation}
Write \(\ell(x)=\mu_x(\{x\})\) on \(I\) and \(\ell(x)=0\) on \(E\).
At \(b\in B\) the value zero is a convention, since the singleton \(\{b\}\)
need not be a piece of \(F(b)\).

Let \(R\subset K\times K\) contain \(\gr F\), and write \(x\to y\)
for \((x,y)\in R\). For every \(b\in B\) assume there are an open
neighborhood \(V_b\) and a continuous map \(H_b:V_b\times[0,1]\to K\)
such that
\begin{align}
 H_b(z,0)&=z,\qquad H_b(z,t)\in\{z\}\cup R(z)
              &&(z\in V_b,\ 0\le t\le1),\label{eq:motion}\\
 H_b(b,t)&\in E\setminus\{b\} &&(0<t\le1),\label{eq:move}
\end{align}
where \(R(z)=\{y:z\to y\}\). The condition of remaining in \(E\)
applies only to the path from \(b\).

\begin{theorem}[Compact viability]\label{th:main}
There is a nonempty compact set \(S\subset K\) such that
\[
             \bigl(R(x)\setminus\{x\}\bigr)\cap S\ne\varnothing
                    \qquad(x\in S).
\]
\end{theorem}

\begin{corollary}\label{cor:lsc}
No real-valued lower semicontinuous function on \(K\) decreases
strictly along every nonconstant transition in \(R\).
\end{corollary}
\begin{proof}
A minimum on \(S\) would admit a strictly smaller value in \(S\).
\end{proof}

\paragraph{Outline of the proof of Theorem~\ref{th:main}.}
Deleting the diagonal from a closed graph can destroy compactness.
A sequence of nonconstant steps may converge to a stationary step
at the boundary of \(W\). We first set aside two cases in which
we can find \(S\) directly. In the remaining case we group steps
into finite paths. The pairs of endpoints form a compact relation
\(D\) disjoint from the diagonal.

If the successive images of \(K\) under \(D\) ever become empty,
we can work backwards from the empty set, partitioning each image
into finitely many relatively open and closed (clopen) sets.
Counting the weight that returns to each cell will give \(m\le0\)
when we reach \(K\). Thus there must be arbitrarily long paths
in \(D\). We shall use these paths twice, first to obtain \(S\)
and then to find a uniformly recurrent trajectory.

\subsection{A compact relation of finite paths}\label{sec:paths}

Write \(d\) for the metric on \(K\) and \(\Delta\) for the
diagonal of \(K\times K\). An \(R\)-path is a finite list
whose consecutive pairs belong to \(R\cup\Delta\). If a closed
\(R\)-path contains a nonconstant step, delete the stationary steps.
The vertices of the resulting cycle give a finite set \(S\) as in
Theorem~\ref{th:main}.

\paragraph{Reaching the open exterior.}
Call \(z\mapsto H_b(z,t)\) on \(V_b\), for fixed \(b,t\), a
\emph{local move}. Let \(B_0\) consist of those points of \(B\)
from which no finite sequence of local moves reaches \(K\setminus W\).
Any sequence that succeeds at one point also succeeds nearby, since
the composition is continuous on an open domain and \(K\setminus W\)
is open. Thus \(B_0\) is compact.

For \(b\in B_0\) and \(0<t\le1\), \eqref{eq:move} gives
\(H_b(b,t)\in E\setminus\{b\}\). This point must lie in \(B_0\).
Otherwise we could reach the exterior from \(b\) by starting with
this move. Hence if \(B_0\ne\varnothing\), we may take \(S=B_0\).

For the rest of the proof of Theorem~\ref{th:main}, assume that
\(B_0=\varnothing\) and every closed \(R\)-path is stationary.

By compactness there is a finite closed cover \(B_1,\ldots,B_q\) of
\(B\) and, on each \(B_j\), a fixed finite sequence of local moves
ending outside \(W\). We obtain continuous paths
\[
 \gamma_j:B_j\times[0,1]\longrightarrow K,\qquad
 \gamma_j(b,0)=b,\qquad \gamma_j(b,1)=u_j(b)\in K\setminus W .
\]
To obtain \(\gamma_j\), run each move from time zero to its
prescribed time before starting the next. At an intermediate time
we have a list of completed moves, one partial move and a stationary
step for each move yet to come. This convention keeps the length
of the list fixed and makes the list of states continuous in both
arguments. The path may pass through \(I\).

\paragraph{Moving all boundary points.}
The paths may disagree on overlaps of the sets \(B_j\). We also
need a single continuous map on \(K\) that moves every boundary
point, though its image need no longer lie outside \(W\).
For each \(b\in B\), choose a continuous cutoff equal to one near \(b\)
and supported in \(V_b\). For a cutoff \(\chi\), the map
\(z\mapsto H_b(z,t\chi(z))\) extends by the identity outside \(V_b\).
At \(t=1\) this map moves every point of a neighborhood of \(b\).
Choose finitely many of the maps whose neighborhoods cover \(B\),
and compose them in a fixed order with common parameter \(t\).
Denote the composition by \(h_t\) and write \(h=h_1\). Then
\[
                 h_0=\id,\qquad h(b)\ne b\quad(b\in B).
\]
Indeed, if \(h(b)=b\), the absence of nonconstant closed paths forces
every step of the composition to fix \(b\), contradicting the cover.
Every \(h_t(z)\) is reached from \(z\) by a finite path whose list of
states is continuous in \((z,t)\).

\paragraph{The relation.}
We can now specify \(D\). For an \(F\)-step followed by \(h\) we
include the pairs
\begin{equation}\label{eq:D1}
  (x,h(y)),\qquad y\in F(x),\quad (y\ne x\ \text{or}\ x\in B).
\end{equation}
For each \(b\in B_j\), \(t\in[0,1]\), put \(z=\gamma_j(b,t)\) and
also include
\begin{equation}\label{eq:D2}
 (b,h(z)),\qquad (b,h(y))\quad(y\in F(z)),\qquad
 (b,h_t(u_j(b))).
\end{equation}
These are all the pairs in \(D\). The reason for including
\eqref{eq:D2} is that the identity at \(b\) may have no weight of
its own. We shall count a whole piece of the fiber by following
\(\gamma_j\) from \(b\) to \(u_j(b)\), where the identity is absent.

The parameter set in \eqref{eq:D1} is compact. It is the graph of
\(F\) with the diagonal over \(I\) removed, and that diagonal is
relatively open by local isolation. The parameter sets in
\eqref{eq:D2} are compact by closedness of the graph and finiteness of
the cover. Hence \(D\) is compact. Each pair is realized by a finite
path of allowed or stationary steps. Such a path always has a
nonconstant step. In \eqref{eq:D1} it either starts with one or moves
a boundary point by \(h\). For the first two pairs in \eqref{eq:D2},
if all steps before \(h\) are stationary then \(h\) starts at \(b\)
and moves it. The last pair passes through \(u_j(b)\ne b\).
In particular \(D\) misses the diagonal.

Moreover, the realizing paths can be taken from a compact set
\(\mathcal L\subset K^{N+1}\) for a single integer \(N\).
For each of the finitely many constructions the list of states
depends continuously on its compact parameter set, including \(y\)
as a parameter when an \(F\)-step is used. Pad the shorter lists at
the end by stationary steps and take the union. This compactness
does not require \(R\) to be closed.

Set \(M_0=K\) and \(M_{n+1}=D(M_n)\), where \(D(M)\) is the union
of the \(D\)-images of points of \(M\). The sets \(M_n\) are
compact by projection and nested by induction.

\begin{lemma}[Concatenation of paths]\label{lem:paths}
If \(M_n\ne\varnothing\) for every \(n\), there is a nonempty
compact, shift-invariant set \(\Omega\subset K^{\Z}\) of
bi-infinite concatenations of lists from \(\mathcal L\), with
all choices of origin allowed. Its projection onto coordinate
zero satisfies the conclusion of Theorem~\ref{th:main}.
\end{lemma}

\begin{proof}
First align the lists at multiples of \(N\). The conditions
\[
             (z_{jN},\ldots,z_{(j+1)N})\in\mathcal L
                        \qquad(j\in\Z)
\]
are closed in \(K^{\Z}\). Any \(n\) consecutive conditions can be
met by realizing a path of \(n\) steps in \(D\), since \(M_n\)
is nonempty. Compactness gives a simultaneous solution. Take the
union of this solution set and its first \(N-1\) translates under
the shift \((\sigma z)_j=z_{j+1}\). The resulting set \(\Omega\)
is compact and \(\sigma\Omega=\Omega\).

Put \(S=\{z_0:z\in\Omega\}\). Every list has distinct endpoints,
so for each \(z\in\Omega\) there is a first \(j>0\) with
\(z_j\ne z_0\). Then \(z_0=z_{j-1}\to z_j\) and \(z_j\in S\)
by shift invariance.
\end{proof}

\subsection{Return weights on a finite partition}\label{sec:weights}

Consider two consecutive images \(M=M_n\) and \(Y=M_{n+1}\), so
\(D(M)=Y\subseteq M\). In counting the weight sent from \(x\in M\)
we leave the isolated identity at \(x\) when \(x\in I\) and apply
\(h\) to every other successor. Thus we assign \(y\in F(x)\) to
\begin{equation}\label{eq:label}
   s_x(y)=
   \begin{cases}
     x,&x\in I,\ y=x,\\
     h(y),&\text{otherwise}.
   \end{cases}
\end{equation}
For fixed \(x\), this assignment is continuous on \(F(x)\) by
isolation. All images except the identity retained at \(x\) lie
in \(Y\) by \eqref{eq:D1}. For a clopen set \(P\subset M\), write
\[
        k^M_P(x)=\mu_x\{y\in F(x):s_x(y)\in P\}.
\]
Since \(D(Y)\subseteq Y\), the same definition applies on \(Y\).
At a boundary point we cannot assume that \(s_x(y)\) is jointly
continuous in \(x\) and \(y\).

We seek a finite clopen partition \(\cP\) of \(M\) with two properties.
\begin{enumerate}
\item For each \(P\in\cP\), the function \(k^M_P\) is constant
on each cell of \(\cP\).
\item For each \(P\in\cP\) and \(x\in P\), one has
\(k^M_P(x)\leq\ell(x)\).
\end{enumerate}
In particular, at every \(x\in E\) the weight returning to its
own cell must be nonpositive. At a point of \(I\) any positive
return weight must be accounted for by the isolated identity.

\begin{lemma}[One step of the induction]\label{lem:induction}
If \(Y\) admits a finite clopen partition with \textup{(i)} and
\textup{(ii)}, then so does \(M\).
\end{lemma}

\begin{proof}
Let \(\cQ=\{Q_1,\ldots,Q_r\}\) be such a partition of \(Y\).
If \(Y=\varnothing\), every fiber over \(M\) consists solely of the
identity at a point of \(I\), by \eqref{eq:D1}. The one-cell partition
of a nonempty \(M\) then suffices. We take the empty partition on the
empty set.

\smallskip\noindent
\emph{Weights after removing the isolated identity.}
For \(1\le i\le r\) and \(x\in M\), put
\[
 r_i(x)=\mu_x\{y\in F(x): h(y)\in Q_i,\
                         (y\ne x\ \text{or}\ x\in B)\}.
\]
This is a piece of the fiber. On the part that remains after the
possible isolated identity is removed, all \(h\)-images lie in \(Y\).
For \(x\in Y\),
\begin{equation}\label{eq:ri}
 r_i(x)=k^Y_{Q_i}(x)-\ell(x)\one_{Q_i}(x).
\end{equation}
Thus \(r_i\le0\) on \(Q_i\), and \(r_i\) is constant on every other
\(Q_j\).

Choose open sets \(U_i\) in \(K\) containing \(Q_i\) with pairwise
disjoint closures. In particular \(\partial U_i\cap Y=\varnothing\).
When \(h(F(z))\subseteq Y\), the weight \(\mu_z(h^{-1}U_i)\) is
locally constant near \(z\), by local invariance and
\(\partial(h^{-1}U_i)\subseteq h^{-1}(\partial U_i)\).
This proves local constancy of \(r_i\) on \(M\setminus W\).
On \(M\cap I\) the same reasoning applies after removing the isolated
identity. Explicitly, near \(x\in I\) take a small open ball \(O\)
about \(x\) with closure in an isolating neighborhood. For nearby
\(z\in M\) the desired weight is
\(\mu_z(h^{-1}U_i\setminus\overline O)\). The fiber at \(x\) misses
the boundary of this open set.

\smallskip\noindent
\emph{Comparison at the boundary.}
Fix \(b\in B\cap M\), choose \(j\) with \(b\in B_j\), and put
\(u=u_j(b)\). By \eqref{eq:D2}, as \(z\) runs along
\(\gamma_j(b,\cdot)\) all the sets \(h(F(z))\) lie in \(Y\).
The weights \(\mu_z(h^{-1}U_i)\) are therefore constant along that
path. As neither endpoint is in \(I\), this gives
\begin{equation}\label{eq:equal}
                         r_i(b)=r_i(u)\qquad(1\le i\le r).
\end{equation}
Also by \eqref{eq:D2}, \(h(\gamma_j(b,\cdot))\) joins \(h(b)\)
to \(h(u)\) in \(Y\), while \(h_t(u)\) joins \(u\) to \(h(u)\) there.
Consequently \(u\) and \(h(b)\) lie in the same cell, say \(Q_a\).
By \eqref{eq:ri} and \eqref{eq:equal}, \(r_a(b)=r_a(u)\le0\).

For \(z\in M\) sufficiently close to \(b\), local invariance at \(b\)
gives \(\mu_z(h^{-1}U_i)=r_i(b)\), and \(h(z)\in U_a\).
All images other than the possible isolated identity are in \(Y\).
Subtracting precisely that identity when \(z\in I\) gives
\begin{equation}\label{eq:local}
              r_i(z)=r_i(b)-\ell(z)\one_{\{i=a\}} .
\end{equation}
In particular the sign test \(r_i>0\) is locally constant at \(b\)
for every \(i\). For \(i=a\) this uses both \(r_a(b)\le0\) and
\(\ell(z)\ge0\). No sign assumption has been made on the other pieces.

\smallskip\noindent
\emph{Constructing the partition.}
Partition \(M\) by the finitely many tests \(r_i>0\). The resulting
partition \(\cP_0\) is clopen. It leaves every \(Q_j\) intact by
\eqref{eq:ri}, and puts each \(b\in B\cap M\) in the same cell as
\(h(b)\), by \eqref{eq:equal} and \(u,h(b)\in Q_a\).

Consider any finite clopen refinement \(\cP\) of \(\cP_0\) preserving
these last two properties. For a cell \(P\) we have
\begin{equation}\label{eq:row}
       k^M_P(z)=\ell(z)\one_P(z)+\sum_{i:\,Q_i\subseteq P} r_i(z).
\end{equation}
For \(z\in P\) each summand is nonpositive, since the test \(r_i>0\)
fails on \(Q_i\) and has a constant answer on \(P\). This proves
\textup{(ii)} for every such refinement.

Each function in \eqref{eq:row} is locally constant on \(M\).
On \(M\setminus W\) this follows directly from local invariance. On
\(I\) it uses local constancy of \(\ell\), obtained by isolating the
identity in a small ball. At \(b\in B\cap M\) the correction in
\eqref{eq:local} cancels the first term in \eqref{eq:row}, since
\(b\) and \(h(b)\) have the same cell. The range is finite by compactness.

Call the vector \((k^M_P(z))_{P\in\cP}\) the row at \(z\).
Split each cell according to the value of this row. On \(Y\) each
entry is the sum of the corresponding \(k^Y_{Q_i}\) by
\eqref{eq:ri}, so no \(Q_j\) splits. The rows at \(b\) and \(u\)
agree by \eqref{eq:equal} and \(\ell(b)=\ell(u)=0\), and the row at
\(u\) is the row at \(h(b)\). Thus the refinement still identifies
\(b\) and \(h(b)\).

\smallskip\noindent
\emph{Termination.}
Refine repeatedly, calling the new cells inside an old cell its
children. The number of cells meeting \(Y\) never decreases and is
at most \(r\). Consider a round \(\cP\mapsto\cP'\) in which this
number stays constant. Each old cell meeting \(Y\) then has
exactly one child meeting \(Y\).

Let \(C'\in\cP'\) meet \(Y\). For inputs in \(C'\), every other
cell disjoint from \(Y\) receives zero weight, by \eqref{eq:label}.
Every other cell meeting \(Y\) has a different parent and receives
the entire weight of its parent. Those parent weights are constant
on \(C'\) by the definition of the refinement. Subtracting from
\(m\) gives constancy of the weight returning to \(C'\) as well.
Hence the next refinement leaves all cells meeting \(Y\) unchanged.
It can split only cells disjoint from \(Y\). After that split, the
weights going to cells meeting \(Y\) are constant on every new cell.
Among cells disjoint from \(Y\) only the input cell can receive
weight, which is again determined by the total \(m\). Thus
\textup{(i)} holds and the induction step is proved.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Section~\ref{sec:paths} gives \(S\) directly if there is a
nonconstant cycle or if \(B_0\ne\varnothing\). In the remaining
case suppose that \(M_n=\varnothing\) for some \(n\). Starting
with the empty partition of \(M_n\), apply
Lemma~\ref{lem:induction} backwards to obtain a partition of
\(M_0=K\) satisfying \textup{(i)} and \textup{(ii)}.
Connectedness makes \(K\) its only cell. For \(x\in K\setminus W\),
property \textup{(ii)} gives
\[
                        m=k^K_K(x)\le\ell(x)=0,
\]
contrary to \(m>0\). Thus every \(M_n\) is nonempty and
Lemma~\ref{lem:paths} gives \(S\).
\end{proof}

\subsection{Exact uniform recurrence}\label{sec:exact}

A sequence in \(K^{\Z}\) is \emph{uniformly recurrent} if each
of its finite blocks recurs within any prescribed accuracy in
every coordinate, with bounded gaps between occurrences. The
bound may depend on the block and on the accuracy.

\begin{theorem}[Exact uniform recurrence]\label{thm:exact}
In addition to the hypotheses of Theorem~\ref{th:main}, assume
that every boundary point can reach \(K\setminus W\) by finitely
many local moves, equivalently \(B_0=\varnothing\). There is a
uniformly recurrent sequence \((x_j)_{j\in\Z}\) whose steps all
belong to \(R\setminus\Delta\) and for which
\begin{equation}\label{eq:window}
 \liminf_{n\to\infty}\ \inf_{k\in\Z}
 \frac1n\sum_{j=k}^{k+n-1}d(x_j,x_{j+1})>0 .
\end{equation}
\end{theorem}

\begin{proof}
If a nonconstant cycle exists, remove its stationary steps and
repeat it in both directions. Take \(N=1\), let \(\mathcal L\)
consist of the individual steps of the cycle and let \(\Omega\)
consist of all shifts of this periodic sequence.
Otherwise the proof of Theorem~\ref{th:main} gives \(\mathcal L\)
and \(\Omega\) as in Lemma~\ref{lem:paths}. In either case
\[
 \delta=\min\{d(v_0,v_N):(v_0,\ldots,v_N)\in\mathcal L\}>0 .
\]
An interval of \(n\) steps contains at least
\(\lfloor n/N\rfloor-1\) complete lists. Hence for every
\(z\in\Omega\) and \(k\in\Z\),
\begin{equation}\label{eq:padded}
 \sum_{j=k}^{k+n-1}d(z_j,z_{j+1})
       \ge \delta\bigl(\lfloor n/N\rfloor-1\bigr).
\end{equation}

Choose a nonempty minimal compact shift-invariant subset
\(\mathcal X\subseteq\Omega\). Every orbit in \(\mathcal X\)
visits each nonempty relatively open set with bounded gaps.
Indeed, the translates of the open set cover \(\mathcal X\) by
minimality, and a finite number suffice. See
\cite[Theorem~3.5 and Proposition~3.12]{EFHN}.

Deleting stationary steps need not be continuous. To make the
deletion compatible with returns, put
\[
 P_j=\{z\in \mathcal X:z_j=z_{j+1}\},\qquad
 \mathcal X_* = \mathcal X\setminus\bigcup_{j\in\Z}\partial_{\mathcal X}P_j .
\]
Each \(P_j\) is closed and its boundary is nowhere dense.
By the Baire category theorem, \(\mathcal X_*\) is a dense
\(G_\delta\) in \(\mathcal X\). At every \(z\in \mathcal X_*\) the
pattern of stationary steps on any fixed finite interval is
locally constant.

Fix such a \(z\). Enumerate the indices of its moving steps in
increasing order as \((i_j)_{j\in\Z}\), possible by
\eqref{eq:padded}. Set \(x_j=z_{i_j}\). Since
\(x_{j+1}=z_{i_j+1}\), each step of \(x\) belongs to
\(R\setminus\Delta\). The sum of the step lengths from \(x_k\) to
\(x_{k+n}\) equals the corresponding sum from \(z_{i_k}\) to
\(z_{i_{k+n}}\), which spans at least \(n\) steps. Thus
\eqref{eq:padded} bounds the left side of \eqref{eq:window}
from below by \(\delta/N\).

Fix \(\eps>0\) and a block \(x_k,\ldots,x_{k+r}\). Consider
the coordinates of \(z\) from \(i_k\) through \(i_{k+r}+1\).
There is a neighborhood of \(z\) in \(\mathcal X\) on which
each of these coordinates stays within \(\eps\) of its value
at \(z\) and the same steps move. At each return to this
neighborhood the positions corresponding to
\(i_k,\ldots,i_{k+r}\) are again successive moving steps.
Their initial states give the required copy of the block.
Deleting stationary steps can only shorten the gaps between
these copies.
\end{proof}

\section{Lyapunov functions at the boundary}\label{sec:geometry}

If a continuous function increases strictly on every nonconstant
step of \(F\), each maximizer has only itself as a successor.
This puts it in \(W\), possibly far from the boundary. What does
\(F\) alone tell us about the function on \(\partial W\)?

Retain the hypotheses on \(K,F,W\) and the weights from
Section~\ref{sec:viability}, including \eqref{eq:isolation}, and
assume that \(K\) is locally connected. We make no assumption on
boundary motions. For the local statement we allow either sign
of the total weight.

\subsection{The boundary alternative}

Let \(f:K\to\R\) be continuous and satisfy
\begin{equation}\label{eq:strict}
 y\in F(x),\quad y\ne x\quad\Longrightarrow\quad f(y)>f(x).
\end{equation}
Write \(U_t=\{x:f(x)>t\}\) and \(L_t=\{x:f(x)\ge t\}\).
Every component \(C\) of \(U_t\) is open in \(K\) by local connectedness,
closed in \(U_t\), and has boundary contained in \(\{f=t\}\).
For \(x\in C\), all successors lie in \(U_t\). Local invariance and
connectedness therefore define the \emph{return weight}
\begin{equation}\label{eq:return}
                 \wt(C)=\mu_x(C),\qquad x\in C .
\end{equation}

\begin{theorem}[Boundary alternative]\label{thm:obstruction}
Suppose \eqref{eq:isolation} and \eqref{eq:strict} hold. Let \(C\) be a
component of \(U_t\) with \(C\cap E\ne\varnothing\) and \(\wt(C)>0\).
There is a point \(b\in C\cap B\) with at least one of the following
properties.
\begin{enumerate}
\item \(b\) is a local maximum of \(f|_E\).
\item Every neighborhood of \(b\) meets at least two distinct components
of \(U_{f(b)}\).
\end{enumerate}
In particular, if \(m>0\), such a point exists in \(B\).
\end{theorem}

In (ii) there are \(x_j,y_j\to b\) lying in different components
of \(\{f>f(b)\}\) for each \(j\). The components are taken in
all of \(K\), and the pair may vary with \(j\). For the last
assertion take \(t<\min_K f\), so that \(C=K\).

\begin{lemma}[Continuation of pieces]\label{lem:pieces}
Let \(X\subset K\), and let \(H\) be open and closed relative to
\(\gr(F|_X)=\{(x,y):x\in X,\ y\in F(x)\}\).
For \(H_x=\{y:(x,y)\in H\}\), the function \(x\mapsto\mu_x(H_x)\)
is locally constant on \(X\).
\end{lemma}

\begin{proof}
Fix \(x\in X\). Choose an open set \(O\) containing \(H_x\) whose
closure misses \(F(x)\setminus H_x\). Both parts of the fiber are
compact. For all \(z\in X\) sufficiently close to \(x\),
\(H_z=F(z)\cap O\). Otherwise a sequence of successors in the symmetric
difference would have a subsequence converging into \(F(x)\). Relative closedness
of \(H\) rules out a limit from \(H_z\) outside \(O\), and relative
closedness of its complement rules out a limit from \(F(z)\setminus H_z\)
in \(\cl O\). Since \(F(x)\) misses \(\partial O\), local invariance
now gives the claim.
\end{proof}

\begin{lemma}[Components inside the fixed set]\label{lem:interior}
If a component \(D\) of \(U_s\) misses \(E\), then
\(\wt(D)=\ell(x)\) for every \(x\in D\).
\end{lemma}

\begin{proof}
A maximizer of \(f\) on \(\cl D\) lies in \(D\), since \(f=s\) on its
boundary. Its only successor in \(D\) is itself by \eqref{eq:strict}.
The assertion follows from \eqref{eq:return} and local constancy of
\(\ell\) on the connected set \(D\subset\inter W\).
\end{proof}

\subsection{Comparison and passage to a limiting level}\label{sec:proof}

Consider a boundary point \(b\in B\) at which both alternatives
fail. Just above the level \(s=f(b)\), all nearby points must
belong to one component. More precisely, there are an open
neighborhood \(V\) of \(b\) and a component \(D_b\) of \(U_s\) with
\begin{equation}\label{eq:one}
    V\cap U_s\subset D_b,\qquad b\in\cl{D_b\cap E}.
\end{equation}
Indeed, failure of (ii) gives at most one component near \(b\), and
failure of (i) supplies higher points of \(E\) arbitrarily close to \(b\).

\begin{lemma}[Comparison at a level]\label{lem:comparison}
Let \(A\subset L_s\) be connected and let \(D\) be a component of
\(U_s\) contained in \(A\). Suppose both alternatives in
Theorem~\ref{thm:obstruction} fail at every point of
\(A\cap B\cap\{f=s\}\). For every \(x\in A\cap E\) with
\(F(x)\subset U_s\),
\begin{equation}\label{eq:bound}
  \mu_x(D)\ \le\
  \begin{cases}
     \wt(D), &D\cap E\ne\varnothing,\\
     0, &D\cap E=\varnothing .
  \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Write \(M\) for the right side of \eqref{eq:bound}. On
\(A\setminus\cl D\), the function \(h(z)=\mu_z(D)\) is defined and
locally constant. A successor on \(\partial D\) would have value \(s\)
and hence, by \eqref{eq:strict}, would have to be \(z\) itself.

We show that \(h\le M\) on the outside of \(\cl D\) near each
\(y\in A\cap\partial D\). There are three cases.

\smallskip\noindent
\emph{Case 1. \(y\notin W\).}
All successors of \(y\) lie in \(U_s\). Local invariance gives
\(\mu_z(D)=\wt(D)\) near \(y\), by comparison with points of \(D\).
Here \(D\) meets the open set \(K\setminus W\), so \(M=\wt(D)\).

\smallskip\noindent
\emph{Case 2. \(y\in\inter W\).}
Take \(V\) as in \eqref{eq:isolation}, small enough that
\(\ell(z)=\ell(y)\) on \(V\).
Over \(V\cap L_s\) the diagonal is a relatively open and closed part
of the graph. Every other successor lies in \(U_s\). Among those other
successors, membership in \(D\) is open and closed relative to the
graph with the diagonal removed. By Lemma~\ref{lem:pieces}, their
weight in \(D\) is constant near \(y\), and evaluation at points of
\(D\) gives \(\wt(D)-\ell(y)\). Thus
\begin{equation}\label{eq:interior}
 h(z)=\wt(D)-\ell(y)
 \qquad \bigl(z\in A\setminus\cl D\text{ near }y\bigr).
\end{equation}
If \(D\) meets \(E\), use \(\ell(y)\ge 0\). Otherwise
Lemma~\ref{lem:interior} gives \(\wt(D)=\ell(y)\).

\smallskip\noindent
\emph{Case 3. \(y\in B\).}
By \eqref{eq:one} and \(y\in\cl D\), there is an open neighborhood
\(V\) of \(y\) with \(V\cap U_s\subset D\) and \(y\in\cl{D\cap E}\).
In particular \(M=\wt(D)\). On the graph over \(V\cap L_s\) consider
the set
\[
 H=\{(z,u)\in\gr(F|_{V\cap L_s}): u\in D\ \text{or}\ u=z\}.
\]
It is relatively open. At a diagonal pair, the second coordinate of every
nearby pair belongs to \(V\), and every such successor distinct from its source
has value greater than \(s\), hence belongs to \(D\).
It is also relatively closed. If successors in \(D\) converge to a
point of \(\partial D\), the limiting successor has value \(s\) and
\eqref{eq:strict} forces equality with its source.

By Lemma~\ref{lem:pieces}, the weight of \(H_z\) near \(y\) equals
\(\wt(D)\), as seen by evaluating it in \(D\). If
\(z\in (A\cap V)\setminus\cl D\), then \(f(z)=s\). Such a \(z\)
cannot belong to \(B\), since failure of (i) there would give points
of \(V\cap U_s\subset D\) arbitrarily close to \(z\).
Consequently the weight of \(H_z\) equals \(h(z)\) when \(z\notin W\)
and \(h(z)+\ell(z)\) when \(z\in\inter W\). This proves the bound.
In this argument the identity at \(y\) itself need never be isolated.

\smallskip
It follows that \(\{z\in A\setminus\cl D:h(z)>M\}\) is both open and
closed in \(A\). Indeed, it is relatively open and closed outside
\(\cl D\) and cannot accumulate at \(A\cap\partial D\). It misses
\(D\), so connectedness makes it empty. For the remaining points in
the assertion, \(x\in D\) gives equality, while
\(x\in\partial D\) and \(F(x)\subset U_s\) imply \(x\notin W\),
which was covered by Case~1.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
Suppose that neither alternative holds in \(C\cap B\).
Consider pairs \((t',C')\) where \(t'\ge t\), \(C'\subseteq C\) is a
component of \(U_{t'}\), \(C'\) meets \(E\), and \(\wt(C')>0\).

\emph{Raising the level.}
Every such pair has another at a strictly higher level inside \(C'\).
Fix \(x\in C'\cap E\). The set \(F(x)\cap C'\) is compact since
\(F(x)\subset U_{t'}\) and \(C'\) is closed in \(U_{t'}\).
For \(t'<r<f(x)\), let \(C_r(x)\) be the component of \(U_r\)
containing \(x\). These open sets increase to \(C'\) as \(r\downarrow t'\).
To see this, their union is open in \(C'\). For any point of \(C'\)
outside the union, choose a connected open neighborhood contained in
\(U_r\) for some \(r>t'\) with \(r<f(x)\). If it met the union, lowering
the level to the smaller of the two relevant thresholds would put the
point in the union. Thus the complement is open as well.
By compactness, \(C_r(x)\) contains all of \(F(x)\cap C'\) for some
\(r>t'\). Evaluation at \(x\) gives \(\wt(C_r(x))=\wt(C')\).

\emph{A limiting level.}
Start with \((t_1,C_1)=(t,C)\). Given \((t_n,C_n)\), let \(s_n\)
be the supremum of levels of the above pairs lying inside \(C_n\).
Choose the next pair inside \(C_n\) with
\[
             t_{n+1}>\max\{t_n,s_n-1/n\}.
\]
Then \(t_n\) increases to some \(s\le\max_K f\), and \(s_n\to s\).
The connected set \(\cl{C_{n+1}}\) lies in \(U_{t_n}\) and meets \(C_n\),
so \(\cl{C_{n+1}}\subseteq C_n\). Thus
\[
       A=\bigcap_{n\ge1}\cl{C_n}=\bigcap_{n\ge1}C_n
\]
is compact and connected, lies in \(L_s\), and meets \(E\) by nested
compactness of the sets \(\cl{C_n}\cap E\).
Every component of \(U_s\) that meets \(A\) lies in \(A\).
No such component meeting \(E\) can have positive return weight.
Otherwise we could raise its level once more, obtaining a level
strictly above \(s\) bounded by every \(s_n\).

\emph{Accounting for the successors.}
Choose \(x\in A\cap E\) with \(F(x)\subset U_s\). In fact any
\(x\in A\cap E\) works unless \(x\in B\) and \(f(x)=s\). In this last
case, the component \(D_x\) from \eqref{eq:one} meets every \(C_n\)
because \(x\in C_n\) and \(C_n\) is open. Hence \(D_x\subset A\),
and we may choose a point of \(D_x\cap E\) instead.

The compact set \(F(x)\subset U_s\) meets only finitely many components
of \(U_s\), say \(D_1,\ldots,D_k\). Each \(D_j\) is either contained in
every \(C_n\) or disjoint from \(C_n\) for all sufficiently large \(n\).
Thus, for all large \(n\), finite additivity gives
\[
  0<\wt(C_n)=\mu_x(C_n)
    =\sum_{\{j:\,D_j\subset A\}}\mu_x(D_j)\le 0 .
\]
The last inequality follows from Lemma~\ref{lem:comparison} and the
choice of \(s\). This contradiction proves the theorem.
\end{proof}

\begin{remark}[A merger of finitely many components]\label{rem:merge}
Suppose \(y\in\inter W\), \(f(y)=s>t\), and \(C\) is the component
of \(U_t\) containing \(y\). Suppose the components of \(C\cap U_s\)
are \(D_1,\ldots,D_d\), each with \(y\in\cl{D_j}\). At \(y\) the only successor in \(C\) of value exactly \(s\)
is \(y\) itself. The
calculation in Case~2 of Lemma~\ref{lem:comparison} gives weight
\(\wt(D_j)-\ell(y)\) to the successors in \(D_j\). Hence
\[
  \wt(C)=\sum_{j=1}^d\wt(D_j)+(1-d)\ell(y).
\]
In particular a unit identity weight gives the correction \(1-d\).
The proof above uses only the one-component comparison, even if
infinitely many levels of merging accumulate.
\end{remark}

\subsection{Successors of parametrized equations}\label{sec:degree}

In the games below, different solutions of the Nash equations can
give the same payoff. To assign a weight to a piece of the payoff
set we count all solutions giving payoffs in that piece. The
following construction uses normalization, additivity, excision
and homotopy invariance of Brouwer degree \cite{BFPS}.

Let \(K\) be a nonempty compact convex subset of a Euclidean space.
Let \(\Omega\subset\R^N\) be a bounded open neighborhood of \(0\), and
let \(D:K\times\cl\Omega\to\R^N\) be continuous. Write \(D_w(p)=D(w,p)\)
and assume
\begin{equation}\label{eq:degree}
  0\notin D_w(\partial\Omega),\qquad \deg(D_w,\Omega,0)=1
  \qquad(w\in K).
\end{equation}
Set \(Z(w)=D_w^{-1}(0)\) and
\(\Gamma=\{(w,p):p\in Z(w)\}\).
Let \(T:\Gamma\to K\) be continuous. Assume
\[
 W=\{w:0\in Z(w)\}\ne\varnothing,\qquad W\ne K,\qquad
 T(w,0)=w\quad(w\in W).
\]
All interiors and boundaries are relative to \(K\). Put
\(B=\partial W\) and \(E=K\setminus\inter W\).
For each \(w\in\inter W\) assume that there are a neighborhood
\(V\subset\inter W\) of \(w\) and an open ball \(P\) centered at zero
with \(\cl P\subset\Omega\) such that
\begin{equation}\label{eq:localdegree}
 Z(z)\cap\cl P=\{0\},\qquad \deg(D_z,P,0)=1
 \qquad(z\in V).
\end{equation}

\begin{proposition}[Successor weights]\label{prop:degree}
Under \eqref{eq:degree} and \eqref{eq:localdegree}, suppose that
\begin{equation}\label{eq:nofix}
   T(w,p)\ne w\qquad ((w,p)\in\Gamma,\ p\ne 0).
\end{equation}
Then \(F(w)=\{T(w,p):p\in Z(w)\}\) has integer weights of total
weight one, fixed set \(W\), and locally isolated diagonal of weight
one on \(\inter W\).
\end{proposition}

\begin{proof}
The graph \(\Gamma\) is closed in \(K\times\cl\Omega\) and misses
\(K\times\partial\Omega\), so it is compact in \(K\times\Omega\).
Its image under
\((w,p)\mapsto(w,T(w,p))\) is the graph of \(F\), and
\eqref{eq:nofix} identifies the fixed set.

For a piece \(Q\) of \(F(w)\), its inverse image
\(P_Q=\{p\in Z(w):T(w,p)\in Q\}\) is a piece of \(Z(w)\).
Choose an open \(O\) with \(\cl O\subset\Omega\) containing \(P_Q\)
whose closure misses \(Z(w)\setminus P_Q\). Define
\[
               \mu_w(Q)=\deg(D_w,O,0).
\]
The empty piece has weight zero. Excision gives independence of \(O\),
and additivity gives finite additivity on pieces. For the entire fiber
the weight equals the degree in \eqref{eq:degree}.

For local invariance, let \(U\) be open in \(K\) with
\(F(w)\cap\partial U=\varnothing\), and use \(Q=F(w)\cap U\).
For all \(z\) sufficiently close to \(w\), no zero of \(D_z\) lies on
\(\partial O\), and the zeros in \(O\) are precisely those whose
successors lie in \(U\). Otherwise compactness of \(\Gamma\) and
continuity of \(T\) would give a zero at \(w\) on \(\partial O\), a
successor on \(\partial U\), or a violation of the choice of \(O\).
For \(z\) close enough the segment from \(w\) to \(z\) stays in this
neighborhood. Homotopy invariance of degree
gives \(\mu_z(U)=\mu_w(U)\).

Finally, if nonzero solutions at \(z_j\to w\in\inter W\) had successors
converging to \(w\), a subsequence would converge to a solution \(p\)
at \(w\). By \eqref{eq:localdegree} this \(p\) would be nonzero, contrary
to \eqref{eq:nofix}. Thus \eqref{eq:isolation} holds after shrinking the
neighborhood, and \eqref{eq:localdegree} gives the stated weight.
\end{proof}

\begin{corollary}[Exterior critical point]\label{cor:smooth}
In the setting above, suppose \(f:K\to\R\) is continuous and
\begin{equation}\label{eq:solutionincrease}
 f(T(w,p))> f(w)\qquad ((w,p)\in\Gamma,\ p\ne 0).
\end{equation}
Then one of the alternatives of Theorem~\ref{thm:obstruction} holds
at some \(b\in B\). If \(f\) is \(C^1\) on a neighborhood of \(K\), then
at such a point
\[
 \nabla f(b)\cdot v\le 0
 \quad\text{for every \(v\) with \(b+tv\in E\) for all sufficiently
 small \(t>0\).}
\]
\end{corollary}

\begin{proof}
Strict increase implies \eqref{eq:nofix}, so
Proposition~\ref{prop:degree} and Theorem~\ref{thm:obstruction} apply.
Suppose \(\nabla f(b)\cdot v>0\) in one of the stated directions.
The ray gives points in \(E\) with larger value arbitrarily close to
\(b\), ruling out (i). Choose \(\tau>0\) small enough that
\(u=b+\tau v\in E\) and \(\nabla f\cdot v>0\) along \([b,u]\).
For \(z\in K\) close enough to \(b\),
\[
 \nabla f\bigl((1-r)z+ru\bigr)\cdot(u-z)>0\qquad(0\le r\le 1)
\]
by continuity and compactness of \([0,1]\). If \(f(z)>f(b)\), the
whole segment \([z,u]\) therefore lies in \(U_{f(b)}\), since \(K\)
is convex. All such \(z\) lie in the same component, ruling out (ii).
\end{proof}

\begin{example}[Both alternatives are needed]\label{ex:split}
Let \(K=[-1,2]\), \(\Omega=(-2,2)\), and \(D_w(p)=p-\max\{-w,0\}\).
Then \(W=[0,2]\), \(E=[-1,0]\) and \(B=\{0\}\).
Take \(T(w,p)=w+p\) on \(\Gamma\) and \(f(w)=w\). Every
nonidentity step ends at zero, the maximum of \(f|_E\), and
\(U_0\) is connected. Only (i) holds.

Now take \(T(w,p)=w+3p\) and \(f(w)=w^2\). A negative \(w\) moves
to \(-2w\). The gain is \(3w^2\), and its ratio to the displacement
is \(|w|\). This time \(0\) is a strict minimum on \(E\). The two
components of \(U_0\) approach zero from opposite sides, so only
(ii) holds, even for this polynomial \(f\).
\end{example}

\section{Activity, costs and potential functions}\label{sec:activity}

Compact viability lets us go on taking nonconstant steps forever.
Yet the sum of their contributions to a quantity of interest may
be finite. In a game, for instance, the contribution of a date
is its conditional probability of termination.

We first ask how much \emph{activity} we can accumulate from a
prescribed point of a compact set \(S\) given by
Theorem~\ref{th:main}. Later, with \(B_0=\varnothing\), we shall
choose the starting point and obtain a positive lower bound on
the average activity over all sufficiently long intervals.

\subsection{Activity on exact trajectories}

Let \(K\) be a subspace of a metric space \(X\). An action \(p\)
has a continuous map \(T_p:X\to X\), a number \(0<a(p)\le1\) and an
open domain \(O_p\subseteq X\). A word is feasible from \(x_0\) if
\(x_{j-1}\in O_{p_j}\) and \(x_j=T_{p_j}x_{j-1}\) for each of its
steps. Write \(A=\sum_j a(p_j)\).

\begin{proposition}\label{prop:activity}
Suppose every nonconstant transition \(x\to y\) of \(R\) is realized
by an action with \(x\in O_p\) and \(T_px=y\). For every
\(x_0\in S\) as in Theorem~\ref{th:main} and every \(L>0\) there is
a feasible finite word from \(x_0\) with \(L\le A<L+1\).
\end{proposition}

\begin{proof}
Let \(V(x)\in[0,\infty]\) be the supremum of the activities of
feasible finite words from \(x\in X\), including the empty word.
It is lower semicontinuous since feasibility of each fixed word
persists on an open neighborhood of its initial state.
Prepending one action gives
\[
                   V(x)\ge a(p)+V(T_px)\qquad(x\in O_p).
\]
If \(V\) were finite anywhere on \(S\), it would have a finite
minimum there. At a minimizer the displayed inequality for a move
to a different point of \(S\) gives a contradiction. Thus \(V=\infty\)
on \(S\). Truncate a word at the first time its activity reaches \(L\).
\end{proof}

\begin{corollary}[Costs at the actual states]\label{cor:cost}
Let \(G_p\subseteq X\) be nominal domains and let
\(c(\cdot,p):X\to[0,\infty)\) be upper semicontinuous for each fixed
\(p\). Suppose every nonconstant transition of \(R\) is realized by an
action with \(x\in G_p\) and \(c(x,p)\le\delta a(p)\).
For any \(x_0\in S\) and \(\rho,\tau,L>0\) there is an exact finite
trajectory from \(x_0\) with
\[
 \begin{gathered}
 L\le A<L+1,\qquad d(x_{j-1},G_{p_j})<\rho,\\
 c(x_{j-1},p_j)<(\delta+\tau)a(p_j)\quad\text{at every step}.
 \end{gathered}
\]
If the hypothesis holds for arbitrarily small \(\delta>0\), allowing
the correspondence and motions to depend on \(\delta\), one can
achieve any prescribed \(L\) and any positive upper bound on total
cost. When the nominal domains are open one can require membership
in \(G_{p_j}\) itself.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:activity} to the open domains
\[
 O_p=\{x:d(x,G_p)<\rho\}\cap
       \{x:c(x,p)<(\delta+\tau)a(p)\},
\]
omitting actions with empty nominal domain. If \(G_p\) is open use
\(G_p\) as the first set. The total cost is less than
\((\delta+\tau)(L+1)\).
\end{proof}

Openness is used one action at a time. In particular we need no
common modulus of continuity for the costs divided by activity.
All the words can start at the same point of \(S\), though their
trajectories may leave \(K\) if \(X\) is larger. A word chosen
for one value of \(L\) need not extend to one for a larger value.
For a single infinite trajectory we shall use either the exact
recurrence of Section~\ref{sec:exact} with activity specified on
transitions, or the nonexpansiveness of the action maps in
Section~\ref{sec:recurrence}.

\subsection{A potential bound on accumulated activity}

How can we tell whether large activity necessarily costs a positive
amount? For this question we can start from any point of \(X\).
Take arbitrary domains \(G_p\subseteq X\), maps \(T_p:X\to X\),
activities \(0<a(p)\le1\) and finite costs \(c(x,p)\ge0\), with
no regularity assumptions. Write \(C\) for the total cost of a
finite feasible trajectory. We ask when the following holds.
\begin{equation}\label{eq:cheap}
 \text{For every }L,\eps>0\text{ some finite trajectory has }
                   A\ge L\text{ and }C\le\eps.
\end{equation}

\begin{proposition}[Potential alternative]\label{prop:alternative}
Property~\eqref{eq:cheap} fails if and only if there are a bounded
function \(V:X\to\R\) and a constant \(\lambda\ge0\) such that
\begin{equation}\label{eq:certificate}
 a(p)\le\lambda c(x,p)+V(x)-V(T_px)\qquad(x\in G_p).
\end{equation}
If jumps \(x\to y\) of zero activity and cost \(d(x,y)\) are also
allowed, failure is equivalent to the existence of a bounded
Lipschitz \(V\) in \eqref{eq:certificate}. On compact \(X\), failure
with jumps for \emph{some} compatible metric is equivalent to the
existence of a continuous \(V\) in \eqref{eq:certificate}.
\end{proposition}

\begin{proof}
A certificate gives \(A\le\lambda C+\sup V-\inf V\) by telescoping.
Conversely, if \eqref{eq:cheap} fails for \(L,\eps\), cut any trajectory
into successive blocks at the first time each block reaches activity
\(L\). Each complete block has activity less than \(L+1\) and costs
more than \(\eps\). The remainder has activity less than \(L\). Hence
\(A\le\lambda C+L\) with \(\lambda=(L+1)/\eps\). Put
\[
 V(x)=\sup_{\pi\text{ from }x}\{A(\pi)-\lambda C(\pi)\},
\]
including the empty trajectory. Then \(0\le V\le L\), and prepending
an action gives \eqref{eq:certificate}.

The proof also works with jumps. Applying the certificate to jumps
in both directions gives \(|V(x)-V(y)|\le\lambda d(x,y)\).
Conversely, a Lipschitz certificate covers the jumps after increasing
\(\lambda\) to at least the Lipschitz constant. For continuous \(V\)
on compact \(X\) use the compatible metric
\(d(x,y)+|V(x)-V(y)|\).
\end{proof}

\paragraph{Open domains and discontinuous potentials.}
The potential in Proposition~\ref{prop:alternative} need not be
continuous. On open domains we can still use the minimum argument
of Corollary~\ref{cor:lsc} by passing to its lower semicontinuous
envelope.
Suppose \eqref{eq:certificate} holds on open domains \(G_p\), each
\(T_p\) is continuous and \(c(\cdot,p)\) is upper semicontinuous.
Assume that every nonconstant transition in Theorem~\ref{th:main}
has a realization with \(x\in G_p\) and \(a(p)>\lambda c(x,p)\).
Define
\[
 V_*(x)=\lim_{r\downarrow0}\inf_{d(z,x)<r}V(z).
\]
Choose \(z_n\to x\) with \(V(z_n)\to V_*(x)\). The same action is
available eventually. Taking lower limits in the inequality for
\(V(z_n)\) gives
\[
 V_*(x)\ge V_*(T_px)+a(p)-\lambda c(x,p)>V_*(T_px).
\]
This contradicts Corollary~\ref{cor:lsc} applied to \(V_*|_K\).

\begin{example}[An obstruction on exact source sets]\label{ex:domain}
Let \(K=[0,1]\times(\R/\Z)\), with the product metric, and let
\(\theta\) be irrational. Give the single-valued map
\[
       F(r,t)=(\min\{2r,1\},\,t+r\theta\pmod1)
\]
unit weight. Its fixed set is \(W=\{0\}\times(\R/\Z)\), so \(I\) is
empty and \(E=K\). For \(r<1/2\) take the local motions
\[
               H((r,t),s)=(r+s/4,t),\qquad 0\le s\le1 .
\]
Let \(R\) be the union of the graph and the motions. All hypotheses
of Theorem~\ref{th:main} hold. The circle \(r=1\) itself is a compact
set of the required kind.

Choose one representative \(t_0\) of each orbit of the irrational
rotation, using choice. Define a bounded function by
\[
 V(r,t)=3-r\quad(r<1),\qquad
 V(1,t_0+n\theta)=\frac{1}{1+e^n}\quad(n\in\Z).
\]
The integer \(n\) is unique once the representatives are fixed.
Every nonconstant transition decreases \(V\) strictly. Below the
top circle the first coordinate strictly increases, and on the
circle the rotation increments \(n\).

For each nonconstant edge \(x\to y\) give it a separate action \(p\)
with nominal domain \(\{x\}\), constant map \(T_p(z)=y\), cost zero
and activity \(a(p)=(V(x)-V(y))/3\). All maps are contractions and
\(0<a(p)\le1\). On the singleton domains the sum telescopes,
giving \(A\le1\) on every finite path. Thus the discontinuous
potential bounds the activity despite compact viability. Allow
each action within any positive distance of its source and
Corollary~\ref{cor:cost} gives arbitrarily large activity at zero
cost.
\end{example}

\subsection{Borel activity on moving transitions}\label{sec:borel}

In Example~\ref{ex:domain} each moving edge has positive activity,
yet no path accumulates more than one unit. The next theorem
shows why the choice of orbit representatives matters.

\begin{theorem}[Borel activity]\label{thm:borel}
Assume the hypotheses of Theorem~\ref{thm:exact}, including
\(B_0=\varnothing\). Let \(a:K\times K\to[0,1]\) be Borel and
strictly positive on \(R\setminus\Delta\). One can choose the
uniformly recurrent trajectory of Theorem~\ref{thm:exact}
so that for some
\(\eta>0\) and integer \(L\ge1\), every \(L\) consecutive steps
include a step with \(a(x_j,x_{j+1})\ge\eta\). In particular,
\[
 \liminf_{n\to\infty}\ \inf_{k\in\Z}
 \frac1n\sum_{j=k}^{k+n-1}a(x_j,x_{j+1})\ge\frac{\eta}{L}>0 .
\]
\end{theorem}

\begin{proof}
Use the minimal system \((\mathcal X,\sigma)\) and the dense
\(G_\delta\) set \(\mathcal X_*\) from the proof of
Theorem~\ref{thm:exact}. The open set
\(U=\{z\in\mathcal X:z_0\ne z_1\}\) is nonempty by
\eqref{eq:padded} and shift invariance. Write
\[
 U=\bigcup_{q\ge1} A_q,\qquad
 A_q=\{z\in U:a(z_0,z_1)\ge 1/q\}.
\]
By the Baire category theorem some \(A_q\) is nonmeager in
\(\mathcal X\). Each \(A_q\) is Borel, hence differs from an
open set by a meager set. Thus there is a nonempty open
\(V\subseteq U\) with \(V\setminus A_q\) meager. Since \(\sigma\)
is a homeomorphism, every translate of \(V\setminus A_q\) is
meager. A second application of the Baire category theorem gives
\[
 z\in\mathcal X_*\setminus
       \bigcup_{j\in\Z}\sigma^j(V\setminus A_q).
\]
Every visit of the orbit of \(z\) to \(V\) now gives a moving
step of activity at least \(1/q\). The visits have bounded gaps
by minimality. Since \(z\in\mathcal X_*\), deletion gives a
uniformly recurrent trajectory and preserves the indicated steps
without increasing the gaps. Take \(\eta=1/q\) and let \(L\)
bound the gaps. Any \(n\) consecutive steps then contribute at
least \(\lfloor n/L\rfloor\eta\).
\end{proof}

The trajectory may depend on \(a\). If activities are assigned
to actions, it suffices that each moving edge \(x\to y\) admit
a realization at \(x\) of activity at least \(a(x,y)\) for such
a Borel function \(a\). Choose these realizations along the
trajectory. No enlargement of the action domains is needed.

\paragraph{An occupation measure.}
For a closed relation, Miller and Akin~\cite{MA} relate invariant
measures to shift-invariant measures on the space of paths.
Here \(R\) need not be closed or even Borel. The compact space
of paths in Section~\ref{sec:exact} lets us specify a Borel
subset of moving edges that carries the entire measure.

\begin{corollary}\label{cor:occupation}
Under the hypotheses of Theorem~\ref{thm:exact}, there are a
Borel probability measure \(\pi\) on \(K\times K\) and a Borel set
\(G\subseteq R\setminus\Delta\) such that
\[
 (\operatorname{pr}_1)_*\pi=(\operatorname{pr}_2)_*\pi,\qquad
 \pi(G)=1,\qquad \int d(x,y)\,\mathrm d\pi(x,y)>0 .
\]
No real-valued Borel function on \(K\) decreases strictly on
every nonconstant transition of \(R\).
\end{corollary}

\begin{proof}
Fix \(z\in\mathcal X\) and take a weak limit \(\mu\) along a
subsequence of the empirical measures
\(n^{-1}\sum_{j=0}^{n-1}\delta_{\sigma^j z}\).
Compactness gives such a limit, and cancellation of all but the
two endpoint terms gives shift invariance. Let \(\nu\) be the
image of \(\mu\) under \(v\mapsto(v_0,v_1)\). Its two marginals
agree. It gives full mass to the compact set
\[
 C=\{(v_0,v_1):v\in\mathcal X\}\subseteq R\cup\Delta .
\]
By continuity of the distance and \eqref{eq:padded},
\(\int d(x,y)\,\mathrm d\nu(x,y)\ge\delta/N\). Thus
\(G=C\setminus\Delta\) has positive mass. Set
\(\pi=\nu|_G/\nu(G)\). The mass removed lies on the diagonal,
so the marginals still agree and the mean displacement is at
least \(\delta/N\).

If \(V:K\to\R\) were Borel and strictly decreasing along all
moving steps, then \(\arctan V(x)-\arctan V(y)\) would be
positive \(\pi\)-almost surely. Its integral is zero because
the marginals agree and \(\arctan V\) is bounded.
\end{proof}

In Example~\ref{ex:domain} one local move takes each boundary
point to the exterior. Hence the function \(V\) constructed
there cannot be Borel. Nor can a Borel function on \(K\times K\)
agree with the assigned activities on all moving edges, since
their sums are bounded by one on every finite path.

\subsection{Failure of exact recurrence on a cylinder}

The next example satisfies the hypotheses of Theorem~\ref{th:main}
with \(R\) closed. No boundary point can reach the exterior, and
every forward trajectory has finite total displacement.

\begin{example}[Finite total displacement]\label{ex:trapped}
Let \(\mathbb T=\R/\Z\) have its usual circle distance and let
\(K=[-1,1]\times\mathbb T\) have the maximum product metric.
Use the continuous map
\[
                       F(r,u)=(\max\{r,0\},u)
\]
with unit weight. Thus \(W=[0,1]\times\mathbb T\),
\(B=\{0\}\times\mathbb T\), and \eqref{eq:isolation} holds.

On \(B\) we want the angular coordinate, represented in \([0,1)\),
to increase without ever reaching \(1\). To extend each motion to
nearby points, first increase their height. For \(0\le\theta\le1\)
put \(b_\theta=(0,\theta\bmod 1)\). For \(z=(r,u)\) with
\(\rho=d(z,b_\theta)\le1/4\) and \(0\le t\le1\), set
\[
 H_\theta(z,t)=
 \left(r+\min\{t,2\rho\},\
       u+\frac{1-\theta}{2}(t-2\rho)_+\pmod 1\right),
 \qquad v_+=\max\{v,0\}.
\]
Let \(R\) consist of \(\gr F\) and all pairs
\((z,H_\theta(z,t))\) just defined. The parameters range over a
compact set. Since \(|r|\le\rho\le1/4\), the new height is at
most \(3/4\), so the formula takes values in \(K\). Continuity
in all parameters gives closedness of \(R\).

For the motion at \(b_\theta\) use the representative
\(0\le\theta<1\) and restrict to \(\rho<1/4\). At the center
the angular coordinate is \(\theta+t(1-\theta)/2\), strictly
between \(\theta\) and \(1\) for \(t>0\). This verifies
\eqref{eq:motion}--\eqref{eq:move}. Including \(\theta=1\)
in the definition of \(R\) keeps the limiting pairs at the
identified endpoint. The height never decreases,
so \(B_0=B\).

Consider any forward trajectory. The total change in height
is at most two. Steps with both endpoints on \(B\) occur in
a single interval, if at all, and their total angular variation
is at most one. An angular change away from the
center of a motion requires \(t>2\rho\) and takes the height to
\[
                     r'=r+2\rho\ge\rho>0 .
\]
Once \(r>0\), every further angular change gives \(r'\ge3r\).
There can be only finitely many such changes. This proves that
the total displacement is finite.

There is even a bounded Borel function increasing strictly on
every moving step. With \(u\) represented in \([0,1)\), take
\[
 V(r,u)=
 \begin{cases}
 r,&r<0,\\
 u,&r=0,\\
 1+r,&r>0 .
 \end{cases}
\]
Every nonconstant step either increases \(r\) or stays on
\(B\) and increases \(u\). Thus \(-V\) decreases strictly along
all moving steps. Equal marginals would force its mean decrease
to be zero, so the measure in Corollary~\ref{cor:occupation}
cannot exist here.
\end{example}

\section{Recurrence and nonexpansive maps}\label{sec:recurrence}

\subsection{One transition with arbitrarily accurate returns}

We return to the general hypotheses of Theorem~\ref{th:main},
allowing \(B_0\ne\varnothing\). As Example~\ref{ex:trapped} shows, a
uniformly recurrent trajectory of moving steps may then fail
to exist. We now allow jumps. If a return takes
\(k\) steps and each error is at most \(\eta\), the bound
\(k\eta\) may grow as we decrease \(\eta\). We shall choose
a single nonconstant transition for which the \emph{total}
error of a return can be made arbitrarily small.

Fix a compatible metric \(d\) on \(K\). We allow two kinds of
steps in a finite path. A transition in \(R\) is free, and a
jump from any \(z\) to any \(z'\) costs \(d(z,z')\). Write
\(c_d(u,v)\) for the infimum of the total cost over paths from
\(u\) to \(v\). This is the barrier construction for strong chains
with free stationary steps allowed \cite{AW}.

\begin{theorem}[A recurrent transition]\label{thm:recurrence}
For any set \(S\) given by Theorem~\ref{th:main}, there exists
\(x_*\to y_*\) with \(x_*,y_*\in S\) and \(x_*\ne y_*\) such that
\begin{equation}\label{eq:barrier}
                    c_d(y_*,x_*)=0
\end{equation}
for every compatible metric \(d\) on \(K\). Every continuous function
nondecreasing along \(R\) takes the same value at \(x_*\) and \(y_*\).
\end{theorem}

\begin{proof}
Let \(\mathcal L\) be the set of continuous functions \(K\to[0,1]\)
nondecreasing along \(R\). As \(K\) is compact metrizable, \(C(K)\)
with the uniform norm is separable. Take a dense sequence \((f_j)\)
in \(\mathcal L\). The uniformly convergent sum
\[
                        g=\sum_{j\ge1}2^{-j} f_j
\]
belongs to \(\mathcal L\). Take a maximizer \(x_*\) of \(g\) on \(S\). By
Theorem~\ref{th:main} there is a different successor \(y_*\in S\).
Monotonicity forces \(g(x_*)=g(y_*)\). Each summand has
nonnegative increment, so equality holds for all \(f_j\), hence for all
of \(\mathcal L\). Rescaling gives the same conclusion for real-valued
continuous functions nondecreasing along \(R\).

Fix any compatible \(d\). The function \(v\mapsto-c_d(y_*,v)\) is
\(1\)-Lipschitz, since a path can be extended by a single jump in either
direction. It is nondecreasing along \(R\), since an allowed transition
is free. Its values at \(x_*\) and \(y_*\) agree, and the latter is zero.
\end{proof}

The proof used compact viability only to find a nonconstant
transition on which \(g\) takes equal values at the two ends.
When \(K\) is locally connected, the boundary alternative gives
such a transition directly and restricts where we need to look
for it.

\begin{corollary}[Recurrence from the boundary alternative]\label{cor:boundaryreturn}
Under the hypotheses of Theorem~\ref{th:main}, suppose \(K\) is locally
connected. A nonconstant transition \(x_*\to y_*\) satisfying
\eqref{eq:barrier} for every compatible metric can be chosen either
in \(\gr F\) or among the transitions \(b\to H_b(b,t)\) with
\(b\in B\) and \(0<t\le1\).
\end{corollary}

\begin{proof}
Form \(g\) from the dense family in \(\mathcal L\) as above.
It suffices to find a transition of the stated form on which \(g\)
has equal endpoint values. Indeed, equality then holds for every
continuous function nondecreasing along \(R\), in particular for
\(v\mapsto-c_d(y_*,v)\).

We may assume that \(g\) increases strictly on every nonconstant
transition of \(F\). Since \(m>0\), Theorem~\ref{thm:obstruction}
gives \(b\in B\). Put \(s=g(b)\). In case \textup{(i)}, the points
\(H_b(b,t)\) lie in \(E\) and tend to \(b\) as \(t\downarrow0\).
Local maximality on \(E\) and monotonicity along \(R\) give
\(g(H_b(b,t))=s\) for all sufficiently small \(t>0\).

In case \textup{(ii)}, suppose \(g(H_b(b,t_0))>s\) for some
\(0<t_0\le1\). The component of \(U_s=\{g>s\}\) containing
\(H_b(b,t_0)\) is open by local connectedness. It therefore
contains \(H_b(z,t_0)\) for all \(z\) sufficiently close to \(b\).
For each such \(z\in U_s\), the entire path from \(z\) to
\(H_b(z,t_0)\) lies in \(U_s\), since \eqref{eq:motion} gives
\(g(H_b(z,t))\ge g(z)>s\) for \(0\le t\le t_0\). Thus all these
\(z\) lie in the same component, contradicting \textup{(ii)}.
Hence \(g(H_b(b,t))=s\) for every \(0<t\le1\) in this case.
In both cases \eqref{eq:move} ensures that the transition is nonconstant.
\end{proof}

In ruling out (ii) we used \(H_b(z,t)\) for points \(z\) near
\(b\). A path from \(b\) alone would not suffice. For instance,
in the second part of Example~\ref{ex:split} adjoin only the
transitions \(0\to-t\) for \(0<t\le1\). The function \(f(w)=w^2\)
still increases strictly on every nonconstant transition. Since
\(f\) is \(4\)-Lipschitz on \(K\) in the Euclidean metric, the
jumps on any return from \(y\) to \(x\) after a nonconstant step
\(x\to y\) cost at least \((f(y)-f(x))/4\).

\subsection{Infinite and periodic trajectories}\label{sec:closing}

View \(K\) as a compact subspace of a metric space \((X,d)\).
Each action \(p\) now has a nonexpansive map \(T_p:X\to X\),
activity \(0<a(p)\le1\) and a domain \(G_p\subseteq K\).
Suppose every nonconstant transition \(x\to y\) has a realizing
pair \((x,p)\), meaning \(x\in G_p\) and \(T_px=y\).
We allow the execution of \(p\) at distance less than \(\rho\) from
\(G_p\). Fix the transition of Theorem~\ref{thm:recurrence} and an
action \(p_*\) realizing it.

For every compatible metric \(d'\) on \(K\) and every \(\eta>0\),
there is a finite list
\begin{equation}\label{eq:total}
\begin{gathered}
 (x_1,p_1)=(x_*,p_*),\quad x_i\in G_{p_i},\quad x_{k+1}=x_1,\\
             \sum_{i=1}^k d'(T_{p_i}x_i,x_{i+1})<\eta .
\end{gathered}
\end{equation}
Start with \(x_*\to y_*\) and follow it by a return of cost less
than \(\eta\). Delete stationary steps, combine successive jumps
and label the remaining transitions by their realizing actions.
This gives \eqref{eq:total}. Now join lists obtained with error
bounds \(\eta/2,\eta/4,\eta/8,\ldots\). The total error stays
below \(\eta\), and every new list starts with \((x_*,p_*)\).

\begin{theorem}[Unbounded activity and closing]\label{thm:periodic}
For each \(\rho>0\) there is an infinite trajectory from \(z_1=x_*\)
satisfying
\[
  z_{i+1}=T_{p_i}z_i,\qquad d(z_i,G_{p_i})<\rho,\qquad
  \sum_{i\ge1}a(p_i)=\infty,\qquad
  \sum_{i\ge1}d(z_i,z_{i+1})=\infty.
\]
It uses \(p_*\) infinitely often. If \(X\) is complete and
\(T_{p_*}\) has Lipschitz constant \(q<1\), there is also a
nonconstant periodic trajectory subject to the same tolerance,
using \(p_*\) in each period. Its initial state can be taken
arbitrarily close to \(x_*\).
\end{theorem}

\begin{proof}
Choose \(\eta<\min\{\rho,d(x_*,y_*)/3\}\). With \(d'=d|_K\),
take an infinite list of total error below \(\eta\). Execute its
actions exactly. Nonexpansiveness gives
\[
 d(z_{i+1},x_{i+1})\le d(z_i,x_i)+d(T_{p_i}x_i,x_{i+1}),
\]
so \(d(z_i,x_i)<\eta\) for every \(i\). At each occurrence of
\((x_*,p_*)\) the actual displacement is at least
\(d(x_*,y_*)-2\eta>0\), and the activity equals the fixed number
\(a(p_*)>0\).

For the periodic assertion, take one list in \eqref{eq:total}.
The composition \(T_{p_k}\circ\cdots\circ T_{p_1}\) is a contraction
with constant at most \(q\). Let \(z_1\) be its fixed point and set
\(z_{i+1}=T_{p_i}z_i\). For each \(i\), denote by \(Q_i\) the composition
of one full turn starting at phase \(i\). It fixes \(z_i\), and its
Lipschitz constant is at most \(q\) since the turn includes \(p_*\).
Successive applications of the triangle inequality and nonexpansiveness
give \(d(Q_i x_i,x_i)<\eta\) by \eqref{eq:total}. Hence
\[
 d(z_i,x_i)\le q\,d(z_i,x_i)+d(Q_i x_i,x_i),
 \qquad
 \max_i d(z_i,x_i)<\frac{\eta}{1-q}.
\]
Choose \(\eta/(1-q)<\min\{\rho,d(x_*,y_*)/3\}\). Then \(z_1\) and
\(z_2=T_{p_*}z_1\) are distinct and all the actions are admissible
within the prescribed tolerance.
\end{proof}

The order of choices matters in the bound \(\eta/(1-q)\). We
choose \(p_*\), hence \(q<1\), before specifying \(\eta\). All
other actions may have Lipschitz constant one. If the relation
itself varies with a parameter, \(p_*\) may vary with it.

\subsection{Two evolutions driven by the same actions}

In the application to games we run two recursions on the same
list of mixed actions. One computes the payoff from following the
list, the other the payoff from a best reply. An error of \(h\)
per date would cost \(kh\) over \(k\) dates, even if the total
activity were small. A change of variables \(\Phi\) will let us
charge \(h a(p)\) for action \(p\). We also allow a difference of
potential values, which telescopes except at jumps.

\begin{theorem}[Comparison]\label{thm:comparison}
Keep the nonexpansive setting above. Let \(S_p:X\to X\) be a second
family of nonexpansive maps. Suppose that for some \(h\ge0\) there
are continuous maps \(\Phi:K\to X\) and \(V:K\to\R\) such that
\(d(\Phi x,x)\le h\) and, for the realizing pairs,
\begin{equation}\label{eq:compare}
  d(S_p\Phi x,\Phi T_px)\le h a(p)+V(x)-V(T_px).
\end{equation}
For every \(L,\eta,\rho>0\) there is a finite word \(p_1,\ldots,p_k\)
with \(L\le A<L+1\) and an initial state \(z_1=w_1\in K\) such that
\[
 z_{i+1}=T_{p_i}z_i,\qquad w_{i+1}=S_{p_i}w_i,\qquad
 d(z_i,G_{p_i})<\rho\quad (1\le i\le k),
\]
and
\begin{equation}\label{eq:track}
          \max_{1\le i\le k+1}d(z_i,w_i)
                    \le h(2+A)+\eta .
\end{equation}
\end{theorem}

\begin{proof}
Use the compatible metric on \(K\) given by
\[
 d'(x,y)=d(x,y)+d(\Phi x,\Phi y)+|V(x)-V(y)|.
\]
Take an infinite list as in \eqref{eq:total} with total \(d'\)-error
less than \(\xi<\min\{\rho,\eta/2\}\). Divide it into successive
blocks by ending each block when its accumulated activity first
reaches \(L\). The activity diverges, so there are infinitely many
blocks.

Write \(e_i=d(S_{p_i}\Phi x_i,\Phi T_{p_i}x_i)\). Summing
\eqref{eq:compare} over the first \(N\) blocks gives
\[
       \sum_i(e_i-h a(p_i))\le\max_K V-\min_K V+\xi .
\]
Indeed, replacing \(V(T_{p_i}x_i)\) by \(V(x_{i+1})\) costs at most
the total \(d'\)-error. For large \(N\) one block has
\(\sum_i e_i\le h A+\eta/2\). Renumber it from \(1\) to \(k\)
and start both evolutions at \(x_1\). Nonexpansiveness gives
\begin{align*}
 d(z_j,x_j)&\le\sum_{i<j} d(T_{p_i}x_i,x_{i+1}),\\
 d(w_j,\Phi x_j)&\le h+\sum_{i<j}
           \bigl(e_i+d(\Phi T_{p_i}x_i,\Phi x_{i+1})\bigr).
\end{align*}
The first inequality gives admissibility. Adding both inequalities
and using \(d(x_j,\Phi x_j)\le h\) proves \eqref{eq:track}.
\end{proof}

We check \eqref{eq:compare} at the original realizing pairs
\((x_j,p_j)\). Once the two evolutions start, neither \(z_j\)
nor \(w_j\) need stay in \(K\). This is why the maps are defined
on the ambient space \(X\).

\section{Exit games and periodic continuation values}\label{sec:games}

\subsection{The game and the equilibrium theorem}

An exit game has one nonabsorbing state. At each date the players
choose their actions simultaneously. Exactly one pure action
profile continues play with certainty. We call the actions in this
profile \emph{passes}. A player whose only action is to pass has
no deviation, so we omit her. If this leaves no players, everyone
passes forever.

Let \(n\ge1\) be the number of remaining players. Player \(i\) can
pass, denoted by \(0_i\), or choose an exit action from a finite
nonempty set \(A_i^+\). Write \(A_i=\{0_i\}\cup A_i^+\),
\(A=\prod_i A_i\) and \(\mathbf 0=(0_1,\ldots,0_n)\). At \(a\ne\mathbf 0\)
play ends with probability \(\alpha_a\in(0,1]\) and pays
\(r_a\in\R^n\) on termination. After a failed attempt or
unanimous passing, play resumes in the same state.
Conditional on the current actions, the draw determining termination
is independent of the past. If play never ends, the payoff is
\(x\in\R^n\). Payoffs are undiscounted.

In the profiles we construct, each player draws her action afresh
at every date, independently of the others, from a distribution
specified in advance. We call a profile \emph{periodic} if these
distributions repeat a finite list starting at date one. A deviator
may observe all past actions and outcomes and use the entire
history in choosing her next action.

\begin{theorem}[Periodic equilibria in exit games]\label{thm:infinite}
For every finite exit game, every \(x\in\R^n\) and every \(\eps>0\),
there is a periodic \(\eps\)-Nash equilibrium in independent
strategies. There is also an eventually stationary \(\eps\)-Nash
equilibrium in independent strategies. In each case the players
need only know the date and whether play continues.
\end{theorem}

The ordinary quitting game has one exit action per player and
\(\alpha_a=1\) for every \(a\ne\mathbf 0\). Here two attempts can
each succeed for certain when made alone and with probability
\(1/10\) when made together. Independent draws determining
whether each attempt counts as a quit cannot reproduce this
rule. Each draw would have to give a quit with certainty.

We first construct a period in which each player has little to
gain by changing her action at a single date. The last example of
this section shows how much she may still gain by changing it at
every date. Section~\ref{sec:infinite} proves
Theorem~\ref{thm:infinite}, using the subgame-perfect result of
Section~\ref{sec:spe} in one case, and then treats long finite
horizons in Corollary~\ref{cor:uniform}.

\subsection{The continuation maps}

For a continuation vector \(w\in\R^n\), the one-stage payoff is
\begin{equation}\label{eq:game}
 g(a,w)=
 \begin{cases}
     w,& a=\mathbf 0,\\
     \alpha_a r_a+(1-\alpha_a)w,& a\ne\mathbf 0.
 \end{cases}
\end{equation}
Set \(\alpha_{\mathbf 0}=0\) and
\(\alpha_*=\min_{a\ne\mathbf 0}\alpha_a>0\). Choose
\(M>1+\max_{a\ne\mathbf 0}\|r_a\|_\infty\) and write
\(K_0=[-M,M]^n\). All payoff spaces carry the supremum norm.
For an independent mixed profile \(p\), write \(p(a)\) for the
probability of \(a\). Extend \(g\) by expectation and put
\[
  \alpha(p)=\sum_{a\ne\mathbf 0} p(a)\alpha_a,\qquad
  T_p w=g(p,w)=\sum_{a\ne\mathbf 0}p(a)\alpha_a r_a+
                   (1-\alpha(p))w .
\]
The map \(T_p\) sends \(K_0\) into itself. A change in the
continuation payoff matters only on survival, so \(T_p\) is a
contraction with constant \(1-\alpha(p)\) whenever \(\alpha(p)>0\).
We call such a profile \(p\) \emph{active}.

The best-response map gives each player the option to change
her current action. It is defined by
\[
 (B_p w)_i=\max_{c_i\in A_i} g_i(c_i,p_{-i},w).
\]
Its \(i\)-th coordinate is a nondecreasing function of \(w_i\) alone,
the maximum of affine functions with slopes in \([0,1]\). Thus
\(B_p\) is nonexpansive on \(\R^n\). At a Nash equilibrium
\(T_pw=B_pw\).

For \(\eps\ge0\), say that \(p\) satisfies the \emph{support condition}
at \(w\) with tolerance \(\eps\) if, for every player \(i\),
\begin{equation}\label{eq:support}
 p_i(a_i)>0\quad\Longrightarrow\quad
 g_i(a_i,p_{-i},w)\ge
       \max_{c_i\in A_i} g_i(c_i,p_{-i},w)-\eps .
\end{equation}
At tolerance zero this is exactly Nash equilibrium of the one-stage
game. For fixed \(p\), each difference of pure-action payoffs changes
by at most \(2\|w-w'\|_\infty\) when the continuation changes from
\(w\) to \(w'\).

\subsection{Degree on a box of continuation values}\label{sec:boxes}

The box \(K_0\) suffices to study deviations at a single date.
In Section~\ref{sec:spe} we raise some of its lower faces to
exclude ties between passing and exiting for certain players.
We give the degree argument once for both boxes.

Represent \(p_i\) by its exit probabilities \(p_{i,c}\) for \(c\in A_i^+\),
with pass probability \(1-\sum_c p_{i,c}\). Write
\[
 P_i=\{u\in\R^{A_i^+}: u_c\ge0,\ \sum_c u_c\le1\},\qquad
 P=\prod_i P_i\subset\R^N,\qquad N=\sum_i |A_i^+| .
\]
The origin represents all players passing. Given a box
\(K=\prod_i[l_i,M]\subseteq K_0\), with \(l_i<M\), define
\[
 h_i=\max_{c\in A_i^+} r_{(c,0_{-i}),i},\qquad
 W=\{w\in K:w_i\ge h_i\text{ for every }i\}.
\]
Against opponents who pass, player \(i\)'s gain from choosing
\(c\in A_i^+\) over passing is
\(\alpha_{(c,0_{-i})}(r_{(c,0_{-i}),i}-w_i)\).
Since the probability of success is positive, the sign depends
only on the two payoffs. Thus \(W\) is precisely the set of
continuations at which unanimous passing is a Nash equilibrium.

Assume \(l_i\ne h_i\) for every \(i\) and \(l_i<h_i\) for at
least one \(i\). Then \(W\) is nonempty and proper. Its relative
interior consists of the points satisfying all the inequalities
strictly. A point \(b\in W\) is on the relative boundary precisely
when some player \(i\) is tied, meaning \(b_i=h_i\).

\begin{lemma}\label{lem:nash}
The Nash equilibria of \eqref{eq:game} are the zeros of a family
satisfying \eqref{eq:degree} and \eqref{eq:localdegree}.
\end{lemma}

\begin{proof}
Let \(\Pi\) be Euclidean projection onto \(P\). For \(u\in P\) define
\[
  \Delta_{i,c}(u,w)=g_i(c,u_{-i},w)-g_i(0_i,u_{-i},w)
             \qquad(c\in A_i^+).
\]
Choose a bounded open ball \(\Omega\) containing \(P\). For \(p\in\cl\Omega\) set
\[
              D_w(p)=p-\Pi\bigl(p+\Delta(\Pi p,w)\bigr).
\]
Every zero belongs to \(P\). There, the projection inequality is
\(\langle\Delta(p,w),u-p\rangle\le0\) for every \(u\in P\).
Varying one block \(u_i\) at a time gives precisely the best-reply
inequalities, and summing them gives the converse.
In the homotopy \(p-\theta\Pi(p+\Delta(\Pi p,w))\), \(0\le\theta\le1\),
all zeros lie in \(P\), since \(0\in P\) and \(P\) is convex. The
identity at \(\theta=0\) has degree one. At any \(w\in\inter W\),
all entries of \(\Delta(0,w)\) are strictly negative. For \(p\) near
zero and \(z\) near \(w\), the vector \(p+\Delta(\Pi p,z)\) is still
strictly negative in every coordinate. Its projection is zero, so
\(D_z(p)=p\) there. This proves \eqref{eq:localdegree}.
\end{proof}

For a tied player \(i\), let \(a=(c,0_{-i})\) be a unilateral
exit attaining \(h_i\). Call \(a\) feasible at \(b\) if
\((1-t)b+tr_a\in K\) for all sufficiently small \(t>0\).

\begin{lemma}[Transitions on the box]\label{lem:box}
Suppose every one-stage Nash equilibrium \(p\) at \(w\in K\)
satisfies \(T_pw\in K\), and at every \(b\in\partial W\) at least
one tied player has a feasible maximizing exit.
Fix \(\kappa>0\). For each active \(p\), put
\[
 G_p=\{w\in K:T_pw\in K\text{ and \eqref{eq:support} holds at }w
                    \text{ with tolerance }\kappa\}.
\]
Either some \(w\in G_p\) satisfies \(T_pw=w\), or the relation
\[
 R=\{(w,w):w\in K\}\cup\{(w,T_pw): p\text{ active},\ w\in G_p\}
\]
satisfies the hypotheses of Theorem~\ref{th:main} with \(F\) the
correspondence of one-stage equilibrium payoffs.
\end{lemma}

\begin{proof}
Assume the first case fails. In particular no active Nash equilibrium
at any \(w\in K\) returns \(w\). Proposition~\ref{prop:degree} and
Lemma~\ref{lem:nash} give \(F\) total weight one and the required
local isolation. The relation contains \(\gr F\).

Fix \(b\in\partial W\), a tied player \(i\) and a feasible maximizing
exit \(a=(c,0_{-i})\). Let \(p(t)\) prescribe \(c\) to \(i\) with
probability \(t\), and pass otherwise, with all opponents passing.
Then
\begin{equation}\label{eq:unilateral}
             T_{p(t)}z=(1-t\alpha_a)z+t\alpha_a r_a .
\end{equation}
At \((b,p(0))\) every pass action and also \(c\) are best replies.
Finiteness and continuity give the support condition with tolerance
\(\kappa\) for all nearby \(z\) and all small enough \(t>0\).

The same choices can ensure \(T_{p(t)}z\in K\) uniformly in a
neighborhood of \(b\). Indeed, where \(b_j=l_j\), feasibility gives
\(r_{a,j}\ge l_j\). The other lower bounds have slack and all upper
bounds hold by convexity. Thus for some \(\tau>0\) we have
\(z\in G_{p(t)}\) throughout that neighborhood when \(0<t\le\tau\).
If \(r_a=b\) this gives the excluded fixed point. Otherwise define
\(H_b(z,t)=T_{p(\tau t)}z\). Its path from \(b\) moves for all
\(t>0\) and keeps coordinate \(i\) equal to \(h_i\), hence stays in
\(E\). This proves \eqref{eq:motion}--\eqref{eq:move}.
\end{proof}

\subsection{Periodic continuation values}

\begin{theorem}[Periodic continuation values]\label{thm:game}
For every \(\eps>0\) there are \(k\ge1\), active independent mixed
profiles \(p^1,\ldots,p^k\), and vectors \(v^1,\ldots,v^k\in K_0\)
such that, with \(v^{k+1}=v^1\),
\begin{equation}\label{eq:cycle}
      v^j=g(p^j,v^{j+1})\qquad (1\le j\le k),
\end{equation}
and \(p^j\) satisfies \eqref{eq:support} at \(v^{j+1}\) with tolerance
\(\eps\). Repeating the profiles terminates play almost surely, and
\(v^j\) is the expected payoff from phase \(j\).
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:box} on \(K_0\) with \(\kappa=\eps/2\).
Every terminal vector is in this box. A fixed point as in the
lemma gives a one-phase cycle. Otherwise use
Theorem~\ref{thm:periodic} with \(X=K_0\), \(\rho=\eps/4\) and
activity \(\alpha(p)\). Every active map contracts. Write
\(z_{i+1}=T_{u_i}z_i\) for one turn of the periodic trajectory, with
\(z_{k+1}=z_1\). Since \(d(z_i,G_{u_i})<\rho\), the support tolerance
at \(z_i\) is at most \(\kappa+2\rho=\eps\).

The maps prepend a date, so play follows the reverse order. With
cyclic indices put \(p^j=u_{k+1-j}\) and \(v^j=z_{k+2-j}\).
Then \(v^{j+1}=z_{k+1-j}\), giving \eqref{eq:cycle} and the stated
support inequalities.
In every case the probability of surviving one period is
\(\prod_{j=1}^k(1-\alpha(p^j))<1\). Repetition therefore terminates
almost surely. The expected payoffs satisfy \eqref{eq:cycle} by
conditioning on the first stage, and the contraction over one period
makes its solution unique.
\end{proof}

\paragraph{A finite block with small regret.}
Suppose we allow a player to change her actions throughout a
finite block. We can choose the block and its terminal continuation
together so that even a best reply over the whole block gains
little. For every box \(K\) as in Lemma~\ref{lem:box} and every
\(s,L>0\), there are \(w\in K\) and a list of active profiles with
\[
 L\le\sum_{j=1}^k\alpha(p^j)<L+1,\qquad
 \|B_{p^1}\cdots B_{p^k}w-T_{p^1}\cdots T_{p^k}w\|_\infty
        \le s(L+4).
\]
Indeed, at support tolerance \(s\alpha_*\),
\[
 \|B_p(w+s\one)-(T_pw+s\one)\|_\infty\le s\alpha(p),
\]
where \(\one\) denotes the all-ones vector. An exit action gains
at most \(s\alpha_*\) before translation and loses at least that
much relative to the translated target. Passing gains at most
\(s\alpha_*\) times the player's prescribed probability of attempting
exit, by averaging over her support. This product is at most
\(s\alpha(p)\). For the reverse inequality use the prescribed mixture.

Apply Lemma~\ref{lem:box} with \(\kappa=s\alpha_*\). At an active
fixed point repeat the profile until the sum first reaches \(L\)
and use nonexpansiveness to add the preceding bounds, with at most
\(2s\) for translating the endpoints. Otherwise apply
Theorem~\ref{thm:comparison} with \(S_p=B_p\),
\(\Phi(w)=w+s\one\), \(V=0\), \(h=\eta=s\), \(a(p)=\alpha(p)\)
and any \(\rho>0\), reversing the word to obtain the order of play.
Here \(w\) is paid if play survives the block. To repeat the
block we would have to justify that continuation by future play.
In proving Theorem~\ref{thm:infinite} we construct the period
directly.

\paragraph{Finite stopping intervals.}
Take \(A_i^+\) to be the dates in a fixed finite interval and
set \(\alpha_a=1\) for \(a\ne\mathbf0\).
At the start of the interval each player chooses a date or passes.
A pass means that she will not stop during this interval. The
earliest date chosen and the set of players choosing it determine
the payoff. Theorem~\ref{thm:game} applies to repetitions of the
same interval, with the support inequalities comparing the choices
made at its start.

For a single interval, Corollary~\ref{cor:smooth} gives a useful
necessary condition. If a smooth \(f\) increases at every active
Nash transition in the box of Lemma~\ref{lem:box}, then at some
\(b\in\partial W\) every feasible tied maximizing exit satisfies
\[
              \alpha_a\nabla f(b)\cdot(r_a-b)\le0 .
\]
Indeed, the segment in \eqref{eq:unilateral} stays in \(E\) near
\(b\). This is the boundary test used for a finite block of dates
in~\cite{Stopping}.

\subsection{The cost of repeating a cycle}

By changing her actions a player may both improve her current
payoff and prolong the game, giving herself more opportunities
to deviate. Fix a cycle satisfying \eqref{eq:cycle} and a player
\(i\). Her opponents repeat their prescribed mixed actions
independently at each date. Fix any bounded payoff for perpetual
continuation. At phase \(j\) denote by \(e_j\) the best one-stage
deviation gain and by \(\beta_j\) the least probability of
termination that \(i\) can induce. Thus
\[
 e_j=\max_{c\in A_i} g_i(c,p^j_{-i},v^{j+1})-v_i^j,\qquad
 \beta_j=\min_{c\in A_i}\alpha(c,p^j_{-i}).
\]
Condition~\eqref{eq:support} gives \(0\le e_j\le\eps\). The probability
\(\beta_j\) may be much smaller than the prescribed \(\alpha(p^j)\).

\begin{proposition}[Accumulation of gains]\label{prop:gain}
If \(S=\prod_{j=1}^k(1-\beta_j)<1\), the gain from an arbitrary
unilateral deviation starting at phase one is at most
\begin{equation}\label{eq:deviation}
        \frac{\displaystyle\sum_{j=1}^k e_j
                 \prod_{\ell<j}(1-\beta_\ell)}{1-S}.
\end{equation}
The corresponding bound at any other phase follows by cyclic permutation.
\end{proposition}

\begin{proof}
Let \(d_j\ge0\) be the supremum of the gain from deviating starting at
phase \(j\), with \(d_{k+1}=d_1\). After any history at which the game
continues, the opponents' future play depends only on the next phase.
Conditional on using a pure action \(c\) now, the gain is at most
\[
 g_i(c,p^j_{-i},v^{j+1})-v_i^j+
       (1-\alpha(c,p^j_{-i}))d_{j+1}.
\]
Taking the supremum yields \(d_j\le e_j+(1-\beta_j)d_{j+1}\).
Iteration for one period and subtraction of \(S d_1\) prove the bound.
\end{proof}

Suppose \(S<1\). If \(e_j\le\tau\beta_j\) for every \(j\), the
gain from any deviation is at most \(\tau\) from every phase,
since the terms \(\beta_j\prod_{\ell<j}(1-\beta_\ell)\) sum to
\(1-S\). For a period of length one the bound is simply
\(e_1/\beta_1\). The support condition in Theorem~\ref{thm:game}
bounds the numerator. In the next example the numerator tends
to zero, yet the ratio tends to \(1/2\) and the player realizes
the full gain.

\begin{example}[A deviation over many stages]\label{ex:deviation}
Use the two-player game of \cite[Example~2]{SV} with payoffs divided
by two. The payoffs when only player 1 quits, only player 2 quits,
or both quit are, respectively,
\[
       r_{\{1\}}=(1/2,1/2),\qquad r_{\{2\}}=(1,1/2),\qquad
       r_{\{1,2\}}=(1/2,1/2).
\]
Perpetual passing pays zero. At each date let the players independently
quit with probabilities \(1/2\) and \(\delta\), where \(0<\delta<1\).
The probability of termination at a date conditional on reaching it is
\((1+\delta)/2\). Conditional on termination, only player 2 quits with
probability \(\delta/(1+\delta)\). Thus the stationary continuation
value of player 1 is
\[
              v_1=\frac12+\frac{\delta}{2(1+\delta)}.
\]
Player 2 is indifferent. For player 1 the gain from passing once
instead of quitting, followed by the prescribed play, is
\[
        \delta+(1-\delta)v_1-\frac12
                     =\frac{\delta}{1+\delta}<\delta .
\]
This one-phase cycle satisfies \eqref{eq:support} with tolerance
\(\delta\). For player 1, \(e_1=\delta/[2(1+\delta)]\) and
\(\beta_1=\delta\). By always passing, player 1 obtains \(1\)
almost surely. The gain
\[
             1-v_1=\frac{1}{2(1+\delta)}=\frac{e_1}{\beta_1}
\]
attains \eqref{eq:deviation} and tends to \(1/2\) as \(\delta\downarrow0\).
\end{example}

The profile in Example~\ref{ex:deviation} is absorbing and
sequentially \(\delta\)-perfect in the sense of Definitions~3.1
and~3.2 of \cite{AKRS}. At every date both pure actions are within
\(\delta\) of the mixed payoff. Yet the gain from always passing
is \(1/[2(1+\delta)]>\delta^{1/6}\) for all sufficiently small
\(\delta\). Thus the conclusion of \cite[Theorem~3.5]{AKRS}
requires a qualification for the given profile. Proposition~2.4
of \cite{SV} allows a different stationary equilibrium. Here one
can take player~1 to pass and player~2 to quit at every date.

\section{Periodic equilibria and uniform payoffs}\label{sec:infinite}

\subsection{Stationary opponents}\label{sec:stationary}

Assume \(n\ge2\). How low can the opponents of \(i\) hold her
payoff by playing the same mixed actions at every date? We require
that at least one opponent attempt exit with positive probability.
Let \(q_{-i}\) range over the product distributions satisfying this
requirement. Every action \(c\) of \(i\), including a pass, then
gives a positive probability of termination. Put
\begin{equation}\label{eq:mu}
 R_i(c,q_{-i})=
    \frac{g_i(c,q_{-i},0)}{\alpha(c,q_{-i})},\qquad
 \nu_i=\inf_{q_{-i}}\max_{c\in A_i} R_i(c,q_{-i}).
\end{equation}
Here \(0\) is the zero continuation vector, so \(R_i(c,q_{-i})\)
is the expected payoff to \(i\) conditional on termination at the
current date.

Suppose the opponents repeat \(q_{-i}\) independently. Whatever
strategy \(i\) uses, the probability of termination at any live
history is at least \(\alpha_*\) times the probability that an
opponent attempts exit. Thus play ends almost surely. Conditional
on the date of termination, the preceding history and \(i\)'s
action at that date, her expected payoff is at most
\(\max_c R_i(c,q_{-i})\). She attains this bound by repeating a
maximizing action. In particular, allowing her to condition on
past failures cannot improve her best reply.

\begin{lemma}[Bounds from stationary opponents]\label{lem:lower}
For every profile \(p\), \(B_p\nu\ge\nu\) coordinatewise. For every
unilateral exit \(a\) by a player other than \(i\),
\begin{equation}\label{eq:solo}
                         \nu_i\le\max\{h_i,r_{a,i}\}.
\end{equation}
\end{lemma}

\begin{proof}
If all opponents always pass, player \(i\) can pass. Otherwise some
\(c\) has \(R_i(c,p_{-i})\ge\nu_i\). Playing it at continuation
\(\nu\) yields at least \(\nu_i\), proving the first assertion.

For the second, let the opponent in \(a\) attempt the specified
exit with probability \(t>0\), with all other opponents passing.
The ratio in \eqref{eq:mu} for a pass is \(r_{a,i}\).
For each exit action of \(i\) its denominator has a positive limit
as \(t\downarrow0\), and the ratio converges to the corresponding
unilateral payoff. Take the maximum over the finitely many actions
and let \(t\downarrow0\).
\end{proof}

The same calculation identifies a stationary equilibrium when
all the opponents strictly prefer one player's exit to their own.
Let \(a^d\) be a maximizing unilateral exit of player \(d\), write
\(u^d=r_{a^d}\), and suppose
\begin{equation}\label{eq:favorable}
                 u^d_j>h_j\qquad(j\ne d).
\end{equation}
Let \(d\) attempt this exit with probability \(t\) at each date,
and let everyone else pass. For \(j\ne d\) the ratio in
\eqref{eq:mu} for passing is \(u^d_j\) for every \(t>0\). For any
exit action of \(j\) the ratio tends to a number at most \(h_j\)
as \(t\downarrow0\). Thus for small enough \(t>0\) all opponents
are best replying. Player \(d\) receives \(h_d\). If \(x_d\le h_d\),
she too is best replying, so the profile is an exact stationary
equilibrium from every date.

To see when this argument applies, separate the players according
to how \(\nu_i\) compares with \(h_i\). Put
\begin{equation}\label{eq:Dplayers}
                  D=\{i:\nu_i\le h_i\}.
\end{equation}
By \eqref{eq:solo}, a player \(i\) outside \(D\) receives at
least \(\nu_i>h_i\) whenever any opponent exits alone. Thus only
a player in \(D\) can receive as little as her own threshold from
a rival's unilateral exit. We shall use recurrence in the following
case.
\begin{equation}\label{eq:Dcondition}
\begin{gathered}
 D\ne\varnothing,\quad\text{and for each }d\in D
 \text{ there is a maximizing unilateral exit }a^d\\
 \text{such that }\quad r_{a^d,j}\le h_j
             \quad\text{for some }j\ne d .
\end{gathered}
\end{equation}
Under \eqref{eq:Dcondition}, Theorem~\ref{thm:spe}\textup{(ii)}
will give a periodic subgame-perfect \(\eps\)-equilibrium for all
\(x\) at once. Its proof uses Lemma~\ref{lem:lower} and the degree
calculation of Section~\ref{sec:boxes} and is independent of
Theorem~\ref{thm:infinite}.

\subsection{A period with one additional date}

Suppose \(D\ne\varnothing\) but \eqref{eq:Dcondition} fails.
Then some \(d\in D\) satisfies \eqref{eq:favorable} for every
maximizing unilateral exit. If \(x_d>h_d\), she would rather wait
forever than attempt such an exit against opponents who always
pass.

Let her opponents attempt exit on just one date at the end of a
long period. Player \(d\) can reach that date for certain by
waiting, so we must control her payoff there. For each of the
others we need only make the probability of reaching that date
small, even if that player deviates.

\begin{lemma}\label{lem:extra}
Suppose \(d\in D\) has a maximizing unilateral exit satisfying
\eqref{eq:favorable}. For every \(\eps>0\) a single periodic
independent profile is an \(\eps\)-Nash equilibrium for all
\(x\in\R^n\). Under any unilateral deviation the conditional
probability of termination over one period has a common positive
lower bound.
\end{lemma}

\begin{proof}
Fix \(0<\eta<\eps\). In the first \(H\) dates let \(d\) attempt
the exit in \(a^d\) with the small probability \(t\) chosen above,
with all opponents passing. On date \(H+1\), let \(d\) attempt
that exit for certain. Let the opponents play a product distribution
\(q_{-d}\) from \eqref{eq:mu} with
\[
           \max_c R_d(c,q_{-d})\le\nu_d+\eta\le h_d+\eta .
\]
Repeat these \(H+1\) dates. On the last date the conditional
probability of termination is at least \(\alpha_*\) if \(d\)
follows her prescription. If she deviates, it is at least
\(\alpha_*\) times the positive probability of an opponent attempting
exit under \(q_{-d}\). In particular play terminates almost surely
under every unilateral deviation.

Put \(\delta=(1-t\alpha_*)^H\). Under prescribed play the probability
of surviving the first \(H\) dates is at most \(\delta\), and
termination there pays \(u^d\). Thus the prescribed payoff to each
\(i\) is at least \(u^d_i-2M\delta\). Under any deviation by \(d\),
her conditional payoff upon termination is at most \(h_d\) on each
of the first \(H\) dates of each period and at most \(h_d+\eta\)
on the last. Her gain is at most \(\eta+2M\delta\).

For \(j\ne d\), the probability of surviving the first \(H\) dates
is at most \(\delta\) even if \(j\) deviates. At each such date
her conditional payoff upon termination is at most \(u^d_j\), by
the choice of \(t\). Hence her payoff is at most \(u^d_j+2M\delta\)
and her gain at most \(4M\delta\). Take \(H\) large enough for both
bounds on gains to be less than \(\eps\).
\end{proof}

\subsection{Changing the continuation}

\begin{lemma}\label{lem:change}
Suppose two profiles agree through date \(H\), terminate almost
surely under every unilateral deviation, and the probability of
surviving \(H\) dates under any such deviation is at most \(\delta\).
The prescribed payoffs differ by at most \(2M\delta\) in each
coordinate and the maximal deviation gains by at most \(4M\delta\).
\end{lemma}

\begin{proof}
Fix a deviation. The two laws agree through date \(H\), so the
payoffs can differ only on survival past \(H\). On that event the
two expected terminal payoffs lie in \([-M,M]\), giving a difference
of at most \(2M\delta\) at the outset. Apply the same estimate to
prescribed play, subtract and take suprema over deviations.
\end{proof}

To pass from a periodic profile to an eventually stationary one,
suppose the probability of termination over each period is at
least \(\rho>0\) under every unilateral deviation. After \(k\)
periods the probability of survival is at most \((1-\rho)^k\).
For \(n\ge2\) we can then switch to a stationary profile in
which two players attempt exit for certain at every date. Even
if one deviates, the other still attempts exit, so
Lemma~\ref{lem:change} applies.

Conversely, suppose the original profile terminates almost surely
under every unilateral deviation and the probability of surviving
a first block of dates is at most \(\delta<1\) under all such
deviations. Repeat the block with fresh randomization. The
probability of surviving \(k\) copies is at most \(\delta^k\),
so the same lemma applies in this direction as well.

\begin{proof}[Proof of Theorem~\ref{thm:infinite}]
A lone player chooses the better of perpetual passing and repeated
attempts at a best exit. Let \(n\ge2\).

Consider first \(D=\varnothing\). If \(x\ge h\), everyone can
simply pass. Otherwise choose \(d\) with \(x_d<h_d\).
By \eqref{eq:solo} every maximizing unilateral exit of \(d\)
satisfies \eqref{eq:favorable}. The stationary equilibrium from
Section~\ref{sec:stationary} applies.

If \(D\ne\varnothing\), use Theorem~\ref{thm:spe}\textup{(ii)}
when \eqref{eq:Dcondition} holds and Lemma~\ref{lem:extra}
otherwise. In both cases we have a periodic \(\eps/2\)-equilibrium
simultaneously for all \(x\), with a positive lower bound \(\rho\)
on termination per period under every deviation. Replacing the
continuation as above adds at most \(4M(1-\rho)^k\) to any gain.
Choose \(k\) large enough to obtain the eventually stationary
\(\eps\)-equilibrium as well.
\end{proof}

\subsection{Uniform equilibrium payoffs}\label{sec:uniform}

We now average the rewards over the first \(N\) dates. While
play is live, unanimous passing pays \(x\). On a date when anyone
attempts exit the reward may be any bounded vector, whether the
attempt succeeds or fails. If play terminates at \(a\), every
date thereafter pays \(r_a\). Write \(\gamma_N(\sigma)\) for the
expected average under the profile \(\sigma\).

\begin{corollary}[Uniform equilibrium]\label{cor:uniform}
Every finite exit game has a uniform equilibrium payoff \(v\in\R^n\).
For each \(\eps>0\) one can choose an integer \(N_0\) and a
periodic independent profile \(\sigma\) depending only on the date
such that, for every \(N\ge N_0\),
\[
 \|\gamma_N(\sigma)-v\|_\infty\le\eps,\qquad
 \sup_{\tau_i}\gamma_{N,i}(\tau_i,\sigma_{-i})
       \le\gamma_{N,i}(\sigma)+\eps\quad(1\le i\le n).
\]
The supremum includes all history-dependent deviations. The same
payoff \(v\) can also be obtained with eventually stationary
profiles. In each case the choices work for all rewards on attempt
dates with a given common bound.
\end{corollary}

\begin{proof}
We adapt the argument of \cite[Proposition~2.13]{SV} for ordinary
quitting games. The additional issue is that any number of attempts
can fail before play ends. Each date with an attempt, however,
ends play with probability at least \(\alpha_*\).

Let \(U(\pi)\) denote the expected payoff under the terminal
criterion of Theorem~\ref{thm:infinite}, and let \(B\) bound the
norms of \(x\), all \(r_a\) and all stage rewards. Write \(\theta\)
for the termination date and \(E_t\) for the event that play is
live at \(t\) and someone attempts exit. For every profile \(\pi\),
\[
 \alpha_*\sum_{t=1}^N\Pr_\pi(E_t)
 \le\sum_{t=1}^N\Pr_\pi(\theta=t)=\Pr_\pi(\theta\le N)\le1 .
\]
Thus the expected number of dates with an attempt is at most
\(1/\alpha_*\), uniformly over all deviations. Paying \(x\) on
every live date changes the expected average by at most
\(2B/(\alpha_*N)\). Denote the stage payoff under this convention
by \(Y_t\).

Let \(\sigma\) be a terminal \(\delta\)-equilibrium that repeats
a period of length \(m\) after \(H\) dates. This includes \(H=0\)
and \(m=1\). If at some phase the prescribed probability of an
attempt is \(q>0\), each period ends play with conditional
probability at least \(\alpha_* q\). The expected number of live
dates is then at most \(H+m/(\alpha_* q)\). Only on these dates
can \(Y_t\) differ from the realized terminal payoff. If the
period prescribes only passes, the two agree for \(t>H\).
In both cases
\(\|\gamma_N(\sigma)-U(\sigma)\|_\infty=O(1/N)\).

If the opponents of \(i\) attempt exit with positive probability
at some phase, the same argument applies uniformly over deviations
by \(i\), using the opponents' probability of an attempt at that
phase. Otherwise for \(t>H\) let \(\tau_i^{<t}\) follow \(\tau_i\)
before \(t\) and pass forever thereafter. Then
\[
 \mathbb E_{(\tau_i,\sigma_{-i})}Y_{t,i}
   = U_i(\tau_i^{<t},\sigma_{-i})\le U_i(\sigma)+\delta .
\]
Indeed, if play is still live at \(t\), the truncated deviation
ensures perpetual passing. Averaging, with at most \(H\) initial
dates left to bound, gives in either case
\[
 \sup_{\tau_i}\gamma_{N,i}(\tau_i,\sigma_{-i})
           \le\gamma_{N,i}(\sigma)+\delta+O(1/N).
\]
The constants may depend on the profile and the reward bound.

Take the periodic and eventually stationary profiles in the proof
of Theorem~\ref{thm:infinite} for \(\eps=1/k\). They either coincide
or, by Lemma~\ref{lem:change}, can be chosen with terminal payoffs
within \(1/k\) of each other. These payoffs lie in the compact convex
hull of \(x\) and the \(r_a\), so along a common subsequence both
converge to some \(v\). Given \(\eps>0\), first fix a pair with
\(1/k\) and both distances to \(v\) below \(\eps/2\), then take
\(N_0\) large enough for both profiles.
\end{proof}

\section{Periodic subgame-perfect equilibria}\label{sec:spe}

A profile is a \emph{subgame-perfect \(\eps\)-equilibrium} if,
after every finite history at which play is still in progress,
no player can gain more than \(\eps\) by changing her entire
future strategy. This includes histories of probability zero
under the profile. For a periodic profile the date determines
the phase, whatever attempts have failed along the way.

\begin{theorem}[Periodic subgame perfection]\label{thm:spe}
Fix a finite exit game apart from the payoff \(x\) for perpetual
continuation. For every \(\eps>0\) the following hold.
\begin{enumerate}
\item A single periodic profile in independent strategies is a
subgame-perfect \(\eps\)-equilibrium for every \(x\) satisfying
\begin{equation}\label{eq:specondition}
             x_i\le h_i=\max_{c\in A_i^+} r_{(c,0_{-i}),i}
                       \qquad(1\le i\le n).
\end{equation}
Play terminates almost surely from every phase under the profile.
\item Suppose \(n\ge2\) and \(D=\{i:\nu_i\le h_i\}\) is nonempty.
If each \(d\in D\) has a maximizing unilateral exit giving some
other player \(j\) at most \(h_j\), a single such profile works
for every \(x\in\R^n\). From every phase the probability of
termination over one period has a positive lower bound uniform
over all unilateral deviations.
\end{enumerate}
\end{theorem}

\paragraph{Which players need to satisfy the condition?}
In a three-player quitting game let the payoffs when players
\(1,2,3\) quit alone be \((0,0,1)\), \((0,0,1)\) and \((1,1,0)\),
respectively. Pay \((-1,-1,1)\) at every simultaneous quit.
Here \(h=0\). By \eqref{eq:solo}, players \(1\) and \(2\) belong
to \(D\). Player \(3\) can always pass and get \(1\) whenever
one or both opponents quit, so \(\nu_3=1\) and \(D=\{1,2\}\).

Part \textup{(ii)} applies. When either player in \(D\) quits
alone she gives the other exactly her threshold. Player~3 gives
both opponents strictly more. Either requiring a strict
inequality or imposing the condition on player~3 would exclude
this game.

\paragraph{Reduction to \textup{(ii)}.}
With one player, repeated attempts at a best exit give
\textup{(i)}. For \(n\ge2\), if \(D=\varnothing\), choose any
\(d\). Then \eqref{eq:solo} gives \eqref{eq:favorable} for any
maximizing unilateral exit of \(d\). If \(D\ne\varnothing\) but \eqref{eq:Dcondition}
fails, some \(d\in D\) satisfies \eqref{eq:favorable} for every
maximizing unilateral exit. In either case the stationary profile
following Lemma~\ref{lem:lower} works from every date whenever
\(x_d\le h_d\), independently of the other perpetual payoffs.

It remains to prove \textup{(ii)}. Recall the last date of the
period in Lemma~\ref{lem:extra}. We bounded an opponent's gain
from deviating at that date by making it unlikely that play
would get that far. Once the date arrives, that probability
drops out of the calculation. We need an estimate valid from
every phase.

\subsection{Incentives from every phase}\label{sec:incentives}

Think of a transition \(w\to y\) as prepending a date to the
continuation \(w\). We allow \(y\) to be an estimate of the
resulting payoff. To bound the effect of this approximation,
we need the least probability of termination that a deviating
player \(i\) can induce against \(p_{-i}\). Write
\[
      \beta_i(p)=\min_{c\in A_i}\alpha(c,p_{-i}).
\]
The \(i\)-th coordinates of both \(T_p\) and \(B_p\) are nondecreasing
functions of \(w_i\) with Lipschitz constant at most \(1-\beta_i(p)\).

\begin{lemma}[Deviation gains over a period]\label{lem:periodbound}
Let \(s>0\). Suppose a finite list of triples \((w^k,p^k,y^k)\),
\(1\le k\le m\), satisfies the coordinatewise inequalities
\begin{equation}\label{eq:spebounds}
  T_{p^k}(w^k-s\one)\ge y^k-s\one,\qquad
  B_{p^k}(w^k+s\one)\le y^k+s\one .
\end{equation}
Use cyclic indices in the order of play and put
\begin{equation}\label{eq:perioderror}
 d_k=\|w^k-y^{k+1}\|_\infty,\quad
 J=\sum_{k=1}^m d_k,\quad
 \rho_i=1-\prod_{k=1}^m(1-\beta_i(p^k)).
\end{equation}
If every \(\rho_i>0\), repeating the list gives player \(i\) a
deviation gain of at most \(2s+2J/\rho_i\) from every phase, for
arbitrary \(x\).
\end{lemma}

\begin{proof}
From any phase, the conditional probability of termination over the
next \(m\) dates is at least \(\rho_i\) under every deviation by \(i\).
Thus play terminates almost surely. Let \(v^k\) be the prescribed
payoff at phase \(k\) and \(V_i^k\) the supremum payoff over all
future strategies of \(i\). These values depend only on the phase
because the opponents draw fresh actions independently of the past.
Conditioning on the first date gives
\[
             v^k=T_{p^k}v^{k+1},\qquad V^k=B_{p^k}V^{k+1}.
\]
In the second identity each coordinate uses its own deviator.
After any failure the deviator can use a strategy arbitrarily close
to the supremum for the next phase.

Put \(E_i^k=\max\{0,y_i^k-s-v_i^k,V_i^k-y_i^k-s\}\).
The next prescribed value is at least \(w_i^k-s-E_i^{k+1}-d_k\),
and the next best deviation value is at most
\(w_i^k+s+E_i^{k+1}+d_k\). By monotonicity, the Lipschitz bounds and
\eqref{eq:spebounds},
\[
         E_i^k\le(1-\beta_i(p^k))(E_i^{k+1}+d_k).
\]
One turn starting at \(k\) gives \(E_i^k\le(1-\rho_i)E_i^k+J\).
Consequently \(V_i^k-v_i^k\le 2s+2J/\rho_i\).
\end{proof}

The bound is \(2s+2J/\rho_i\) even for a very long period.
The two inequalities in \eqref{eq:spebounds} carry an interval
of radius \(s\) from one date to the preceding date. We pay
for its width only once. What accumulates is the mismatch
between each proposed continuation and the next output.

\subsection{Two ways of prepending a date}\label{sec:outputs}

Choose \(0<s<\min\{1,\eps/4\}\) so small that
\(\nu_j-s>h_j\) for every \(j\notin D\). Work on the box
\[
             K_s=\prod_j[\nu_j-s,M],\qquad
             W=\{w\in K_s:w\ge h\}.
\]
Each \(\nu_j\) lies between the smallest and largest terminal
payoffs to \(j\), so \(K_s\subset K_0\). For \(j\notin D\), even
the lowest continuation in this box gives \(j\) strictly more
than \(h_j\). Hence only players in \(D\) can be tied at the
relative boundary of \(W\). Since \(D\ne\varnothing\), the set
\(W\) is nonempty and proper. For each \(d\in D\), fix a maximizing
unilateral exit \(a^d\) as in \eqref{eq:Dcondition}, and write
\(u^d=r_{a^d}\).

\paragraph{Nash equilibria.}
We keep the one-stage Nash equations of Lemma~\ref{lem:nash}
and change the payoff we assign to a solution. For a solution
\(p\) at continuation \(w\in K_s\), choose the largest output
\(y\) allowed by the first inequality of \eqref{eq:spebounds},
\begin{equation}\label{eq:speN}
           y=T_p(w-s\one)+s\one=T_pw+s\alpha(p)\one .
\end{equation}
The second inequality holds as well, since
\(B_p(w+s\one)\le B_pw+s\one=T_pw+s\one\le y+s\one\).
By monotonicity, nonexpansiveness and Lemma~\ref{lem:lower},
\[
          y\ge T_pw=B_pw\ge B_p(\nu-s\one)
                          \ge B_p\nu-s\one\ge\nu-s\one .
\]
The upper bound follows since \(y\) is a convex combination of
\(w\) and vectors \(r_a+s\one\) in \(K_0\). Thus \(y\in K_s\).
The output at unanimous passing remains \(w\).

\paragraph{Boundary motions.}
At \(b\in\partial W\) let \(d\) be the least index with
\(b_d=h_d\). As observed above, \(d\in D\).
Only \(d\) attempts exit, using the action in \(a^d\) with
probability \(t\). Denote this profile by \(p(t)\) and put
\(A_t=\alpha(p(t))=t\alpha_{a^d}\). For \(w\) near \(b\), define
\(y_i+s\) to be the payoff from passing at continuation \(w+s\one\).
Explicitly,
\begin{equation}\label{eq:speD}
        y_d=w_d,\qquad
        y_j=(1-A_t)w_j+A_t(u^d_j-s)\quad(j\ne d).
\end{equation}
At \(w=b,t=0\) each exit action \(c\in A_i^+\) satisfies
\[
  g_i(c,0_{-i},b+s\one)-(b_i+s)
       =\alpha_{(c,0_{-i})}(r_{(c,0_{-i}),i}-b_i-s)
       \le -s\alpha_* .
\]
Hence by continuity and finiteness, passing remains optimal at
\(w+s\one\) for nearby \(w\) and small \(t\). This gives equality
in the second bound of \eqref{eq:spebounds}. For the first bound,
\[
  \bigl(T_{p(t)}(w-s\one)\bigr)_i-(y_i-s)
    =\begin{cases}
       A_t(h_d-w_d+s),& i=d,\\
       2sA_t,& i\ne d .
     \end{cases}
\]
Both expressions are nonnegative near \(b\) because \(b_d=h_d\).

To check \(y\in K_s\), take \(j\ne d\). If \(j\notin D\), then
\eqref{eq:solo} gives \(u^d_j\ge\nu_j\), so the target
\(u^d_j-s\) respects the lower bound. If \(j\in D\), there is
strict slack at \(t=0\), since \(b_j\ge h_j>\nu_j-s\).
All upper bounds hold by convexity. Thus a relative neighborhood
of \(b\) and a common interval \(0\le t\le t_b\), \(t_b>0\),
suffice for feasibility and both incentive bounds.

Starting at \(b\), coordinate \(d\) stays at \(h_d\), keeping the
motion outside \(\inter W\). By \eqref{eq:Dcondition} there is
a \(j\ne d\) with
\[
                   u^d_j-s<h_j\le b_j .
\]
Thus the motion leaves \(b\) for every \(t>0\). This is where
we use the shift by \(s\) in \eqref{eq:speD}. Even in the case
\(u^d_j=h_j=b_j\), coordinate \(j\) falls by \(sA_t\).

\paragraph{Reaching the exterior.}
The choice of the least tied index ensures that these motions
satisfy the extra hypothesis of Theorem~\ref{thm:exact}.
Rescale each interval \([0,t_b]\) to \([0,1]\) and define
\(B_0\) as in Section~\ref{sec:paths}, with exterior
\(K_s\setminus W\).

Suppose \(B_0\ne\varnothing\). Let \(d\) be the least index tied
anywhere on \(B_0\). The exit \(a^d\) is fixed, so we can fix
\(j\ne d\) with \(u^d_j\le h_j\) by \eqref{eq:Dcondition}.
Choose \(b\) to minimize coordinate \(j\) among the points
of \(B_0\) where \(d\) is tied. This is possible by compactness of
\[
                       \{w\in B_0:w_d=h_d\}.
\]
At \(b\) the rule selects \(d\). For any \(0<t\le t_b\) the
point \(y\) in \eqref{eq:speD} must still belong to \(B_0\),
since otherwise we could start with this move and reach the
exterior. But \(y_d=h_d\) and
\[
             y_j-b_j=A_t(u^d_j-s-b_j)\le -sA_t<0 ,
\]
contradicting minimality. Thus \(B_0=\varnothing\).

\paragraph{Closing the period.}
We shall keep one triple \((w_*,p_*,y_*)\) unchanged as we make
the total mismatch \(J\) arbitrarily small. If an active Nash
profile in \eqref{eq:speN} gives \(y=w\), that triple alone forms
a period with \(J=0\).

Otherwise \eqref{eq:nofix} holds for the continuous output in
\eqref{eq:speN}. By Lemma~\ref{lem:nash} and
Proposition~\ref{prop:degree}, the resulting payoff correspondence
has total weight one, fixed set \(W\) and an isolated identity
of weight one on \(\inter W\). Adjoin the transitions
\eqref{eq:speD} and the diagonal. The rescaled motions satisfy
\eqref{eq:motion}--\eqref{eq:move}.

Take a uniformly recurrent trajectory \((z_\ell)_{\ell\in\Z}\)
from Theorem~\ref{thm:exact}. Fix a profile \(p_*\) realizing
\(z_0\to z_1\) and put \((w_*,y_*)=(z_0,z_1)\). For any
\(\xi>0\) there is an \(m\ge1\) with
\(\|z_m-z_0\|_\infty<\xi\). Each step prepends a date, so we
read the first \(m\) steps in reverse order. For \(1\le k\le m\)
take
\[
         w^k=z_{m-k},\qquad y^k=z_{m-k+1}
\]
and let \(p^k\) realize this transition, with \(p^m=p_*\).
Then \eqref{eq:spebounds} holds at every date. The intermediate
continuations match exactly, since \(w^k=y^{k+1}\) for \(k<m\).
Thus \eqref{eq:perioderror} gives
\[
                   J=d_m=\|z_0-z_m\|_\infty<\xi .
\]

\paragraph{An alternative using the boundary theorem.}
The rest of the proof needs only a fixed triple and arbitrarily
small \(J\). Since \(K_s\) is locally connected,
Corollary~\ref{cor:boundaryreturn} gives a nonconstant transition
with arbitrarily accurate returns directly from
Theorem~\ref{thm:obstruction}, independently of the partition
argument. Fix one realization of this transition and follow it
by a return. Delete stationary steps, combine successive jumps
and reverse the order of the transitions as above. Each mismatch
\(d_k\) is the distance from \(y^{k+1}\) to \(w^k\), so \(J\)
is at most the total jump length. Theorem~\ref{thm:recurrence}
gives the same construction from compact viability alone.

\subsection{Termination under unilateral deviations}\label{sec:force}

The bound in Lemma~\ref{lem:periodbound} is useful only if we
can control \(J/\rho_i\). We shall bound \(\rho_i\) away from
zero independently of how small we make \(J\). Let \(q_{-i}(p)\)
be the probability that at least one opponent of \(i\) attempts
exit. Since \(\beta_i(p)\ge\alpha_*q_{-i}(p)\), it suffices to
bound the sum of these probabilities over one period from below.

Suppose first that all opponents of \(i\) pass. At an active Nash
transition, player \(i\) can secure \(w_i\) by passing, so the
addition in \eqref{eq:speN} gives \(y_i>w_i\). A boundary motion
by \(i\), however, leaves \(w_i\) unchanged. It moves the other
coordinates towards \(z^i=(u^i_j-s)_{j\ne i}\). Subtracting a
small multiple of the distance to \(z^i\) makes the resulting
function increase in both cases. We need this correction only
for players in \(D\), since they alone supply boundary motions.
Put
\[
 \lambda=\frac{s}{4M},\qquad C=2M+1,\qquad
 L_i(w)=
 \begin{cases}
  w_i-\lambda\|w_{-i}-z^i\|_\infty,&i\in D,\\
  w_i,&i\notin D .
 \end{cases}
\]

\begin{lemma}[A potential for each player]\label{lem:drift}
For every transition above and every player \(i\),
\begin{equation}\label{eq:drift}
        L_i(y)-L_i(w)+C q_{-i}(p)\ge0 .
\end{equation}
The inequality is strict for every active Nash transition and
every nonconstant boundary motion.
\end{lemma}

\begin{proof}
At a Nash equilibrium, \(i\) can pass. Passing yields at least
\(w_i-2M q_{-i}(p)\), since the payoff can differ from \(w_i\)
only if an opponent attempts exit. Thus \eqref{eq:speN} gives
\[
    y_i-w_i\ge s\alpha(p)-2M q_{-i}(p),\qquad
    \|y-w\|_\infty\le 2M\alpha(p).
\]
The second bound uses \(r_a+s\one\in K_0\). The left side of
\eqref{eq:drift} is therefore at least
\((s-2M\lambda)\alpha(p)=s\alpha(p)/2\).

For a boundary motion by \(i\), necessarily \(i\in D\), and
\eqref{eq:speD} gives
\[
 L_i(y)-L_i(w)
   =\lambda A_t\|w_{-i}-z^i\|_\infty
   =\lambda\|y-w\|_\infty .
\]
Here it matters that the same maximizing exit was chosen for \(i\)
at every boundary point where she moves. For a motion by \(d\ne i\),
we have \(q_{-i}(p)=t\) and \(\|y-w\|_\infty\le 2Mt\).
Since \(L_i\) is \((1+\lambda)\)-Lipschitz and
\(2M(1+\lambda)<C\), the result follows.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:spe}]
The fixed triple gives a number
\[
  \eta=\min_i\{L_i(y_*)-L_i(w_*)+Cq_{-i}(p_*)\}>0
\]
independent of the accuracy of the return. Sum \eqref{eq:drift}
over the list, retaining at least \(\eta\) at this triple. When
we sum the potential differences, only the mismatches contribute
to the upper bound, since
\[
 \sum_k\bigl(L_i(y^k)-L_i(w^k)\bigr)
   =\sum_k\bigl(L_i(y^{k+1})-L_i(w^k)\bigr)\le(1+\lambda)J .
\]
Consequently \(C\sum_k q_{-i}(p^k)\ge\eta-(1+\lambda)J\).
For \(J\le\eta/[2(1+\lambda)]\) it follows that
\[
 \rho_i\ge 1-\exp\Bigl(-\alpha_*\sum_k q_{-i}(p^k)\Bigr)
        \ge 1-\exp\bigl(-\alpha_*\eta/(2C)\bigr)=:\rho_*>0 .
\]
The lower bound \(\rho_*\) depends on \(s\) and the chosen
triple, both fixed before we choose the return. We may therefore
take \(J\) small enough that \(2s+2J/\rho_*<\eps\).
Lemma~\ref{lem:periodbound} gives this bound on deviation gains
from every phase, including after any sequence of failed attempts.
\end{proof}

\subsection{Two players attempting exit at different rates}

In Lemma~\ref{lem:extra} the opponents of \(d\) wait until the
last date of the period to attempt exit. Suppose one opponent
alone can hold \(d\) to \(h_d\) or less when she waits. We can
let that opponent attempt exit at every date, so rarely that
almost all terminations under prescribed play are still due to
\(d\) alone. If \(d\) always passes, the rare attempts become
the only way play can end.

\begin{proposition}\label{prop:tworates}
Suppose a maximizing unilateral exit \(a^d\) of player \(d\) gives
\(u^d=r_{a^d}\ge h\). Suppose also that some unilateral exit \(a\)
of a player \(k\ne d\) gives \(r_{a,d}\le h_d\). For each \(\eps>0\)
a single stationary profile in independent strategies is a
subgame-perfect \(\eps\)-equilibrium for every \(x\in\R^n\).
The exit \(a\) need not maximize player \(k\)'s unilateral payoff.
\end{proposition}

\begin{proof}
On each date let \(d\) attempt her exit with probability \(t\)
and \(k\) attempt hers with probability \(t^2\), independently.
Everyone else passes. Write \(p(t)\) for this mixed profile.
For \(0<t<1\), every player faces an opponent who attempts exit
with positive probability. Hence play terminates almost surely
under every unilateral deviation, and the best deviation payoff
from any live history is \(\max_{c\in A_i}R_i(c,p_{-i}(t))\)
by Section~\ref{sec:stationary}.

The probability of termination on a date through \(a^d\) is
\(t(1-t^2)\alpha_{a^d}\), whereas all other ways of terminating
have total probability at most \(t^2\). Thus the prescribed payoff
converges to \(u^d\) as \(t\downarrow0\). For every exit action
\(c\in A_i^+\), the ratio in \eqref{eq:mu} converges to
\(r_{(c,0_{-i}),i}\le h_i\). For passing we have
\[
 R_d(0_d,p_{-d}(t))=r_{a,d}\le h_d,\qquad
 R_j(0_j,p_{-j}(t))\longrightarrow u^d_j\quad(j\ne d).
\]
Indeed, when \(d\) passes only \(k\) can end play, whereas for
any other player who passes, the share of terminations due to
\(a^d\) tends to one. Since \(u^d_d=h_d\) and \(u^d\ge h\),
all deviation gains tend to zero. The bounds are independent of
\(x\) and of the starting history.
\end{proof}

\subsection{Subgame-perfect equilibrium payoffs}

Following \cite[Definition~2.2]{APS}, call \(v\) a subgame-perfect
equilibrium payoff if it is the limit, as \(\eps\downarrow0\), of
initial payoffs of subgame-perfect \(\eps\)-equilibria.

\begin{corollary}\label{cor:spepayoff}
Every finite exit game covered by Theorem~\ref{thm:spe} or
Proposition~\ref{prop:tworates} has a subgame-perfect equilibrium payoff.
In particular this holds in
quitting games with any finite number of players whenever each
player weakly prefers quitting alone to perpetual continuation.
The payoffs for simultaneous quitting are arbitrary.
\end{corollary}

\begin{proof}
Take the corresponding profiles for \(\eps=1/m\).
Their payoffs belong to the compact convex hull of the terminal
vectors. Choose a convergent subsequence indexed by \(m_k\).
For each \(\eps>0\) use the first member with \(1/m_k\le\eps\).
Its payoff tends to the subsequential limit as \(\eps\downarrow0\).
\end{proof}

To compare this with the question in \cite[Section~2.1]{APS},
subtract \(h_i\) from every payoff to player \(i\), including
\(x_i\). The question for four or more players assumes
\(x_i-h_i<0\) for all \(i\). Corollary~\ref{cor:spepayoff}
also covers \(x_i-h_i=0\) for some or all players.

\paragraph{Long finite horizons.}
For each \(x\) covered by Corollary~\ref{cor:spepayoff}, the periodic
profiles also give the deviation bound of Corollary~\ref{cor:uniform}
after every live history, with averages taken over the next \(N\)
dates. Indeed, start with the corresponding subgame-perfect
\(\eps/2\)-equilibrium. For a period built using
Lemma~\ref{lem:periodbound}, the expected number of live dates is
at most \(m/\rho_i\) under any deviation by \(i\), from any phase.
The estimate on attempt dates in Section~\ref{sec:uniform} and this
bound give an \(O(1/N)\) difference between the average and terminal
criteria, uniformly over starting histories and deviations. In the
stationary case the argument of Section~\ref{sec:uniform} applies
with \(H=0\), including the truncation when all opponents pass.
Thus a common \(N_0\) suffices for the deviation bound \(\eps\).
The prescribed payoff itself may depend on the starting phase.

\subsection{Dependence on the perpetual payoff}

\begin{example}[Two perpetual payoffs]\label{ex:twopayoffs}
In a three-player quitting game a sole quitter gets \(0\) and
the others get \(1\). If several quit, each quitter gets \(-300\)
and any passer gets \(-1\). Here \(h=0\) and \(\nu_i\le-1\)
for every \(i\), by taking both opponents to quit for certain.

For each \(\eps>0\), Lemma~\ref{lem:extra} gives one periodic
\(\eps\)-Nash equilibrium for all \(x\). If we fix \(x\) first,
we can even find an exact stationary subgame-perfect equilibrium.
For \(x\ge0\) everyone passes. Otherwise use
Section~\ref{sec:stationary} with any \(d\) such that \(x_d<0\).

Now change only player~1's perpetual payoff. No independent
profile, periodic or otherwise, is a subgame-perfect
\(1/10\)-equilibrium for both
\[
             x^-=(-1,1,1)\qquad\text{and}\qquad x^+=(1,1,1).
\]
\end{example}

\begin{proof}
Suppose a profile works for both vectors. From any live history
let \(S_m\) be the probability of surviving \(m\) more dates.
If \(S_\infty=\lim_m S_m>0\), the conditional probability of
perpetual passing after those dates is \(S_\infty/S_m\to1\).
Under \(x^-\), player~1's continuation payoff then tends to \(-1\),
while quitting immediately gives a payoff tending to \(0\) since
both opponents pass with probability tending to one. This violates
subgame perfection.

Thus play terminates almost surely from every live history, also
under \(x^+\). Fix such a history and let \(P\) be the probability
of eventual simultaneous quitting. Always passing secures at least
\(-1\), so each player must get at least \(-1.1\). A sole quit
pays \(2\) in total and a simultaneous quit at most \(-601\). Hence
\[
              -3.3\le 2(1-P)-601P,\qquad
              P\le 5.3/603<0.01 .
\]
Fix a player \(i\). By independence the current quitting probabilities
of her opponents satisfy \(p_jp_k\le P\). If \(p_j+p_k>0\), the probability
that both quit now, conditional on at least one quitting, is
\[
       \frac{p_jp_k}{p_j+p_k-p_jp_k}
           \le\sqrt{p_jp_k}<0.1 .
\]
This estimate holds after every live history, including those
off the equilibrium path. Suppose \(i\) always passes. On the first
date an opponent quits she receives \(1\) unless both quit, in
which case she receives \(-1\). If neither ever quits she also
receives \(1\). The probability of the loss is at most \(0.1\),
so she can secure \(0.8\). The prescribed payoffs must therefore
sum to at least \(3(0.8-0.1)=2.1\), a contradiction.
\end{proof}

\paragraph{The remaining question.}
Example~\ref{ex:twopayoffs} rules out choosing a common profile
even for two perpetual payoff vectors. What if we fix \(x\)
before choosing the profile? Does every finite exit game then
admit a periodic subgame-perfect \(\eps\)-equilibrium in
independent strategies for every \(\eps>0\)?

The stationary argument settles \(D=\varnothing\). Suppose
\(D\ne\varnothing\) and \eqref{eq:Dcondition} fails. Some
\(d\in D\) then satisfies \eqref{eq:favorable} for every
maximizing exit \(a^d\). Fix one such exit. For small \(s>0\), set
\(b_d=h_d\) and \(b_j=u^d_j-s\) for
\(j\ne d\). Then \(b\in\partial W\) in \(K_s\), and only \(d\)
is tied. The boundary motion \eqref{eq:speD} fixes \(b\).
For small \(t>0\) the same profile \(p(t)\) is a Nash equilibrium
at \(b\), since the others still strictly prefer passing. But
the output \eqref{eq:speN} raises \(b_d\) by \(sA_t\) and moves
\(b\) into \(\inter W\). Neither construction supplies the boundary
motion required by Theorem~\ref{th:main}.

By Section~\ref{sec:stationary} and Proposition~\ref{prop:tworates}
we may restrict attention to \(x_d>h_d\) and to games in which
every rival unilateral exit pays \(d\) strictly more than \(h_d\).
Since \(\nu_d\le h_d\), some simultaneous attempts by her opponents
must then pay \(d\) at most \(h_d\) when she passes. Otherwise,
by finiteness, the ratio for passing in \eqref{eq:mu} would
exceed \(h_d\) by a positive amount independent of \(q_{-d}\).

Lemma~\ref{lem:extra} uses just such attempts on the last date of
a period to limit \(d\)'s gain from waiting. The difficulty is
the one we met at date two of the opening example. Making the
last date unlikely to occur gives no bound on what the other
players can gain once they reach it.

\paragraph{Acknowledgment.}
The author used OpenAI's Codex to help develop the arguments for
compact viability and recurrence and their applications to absorbing
games, check the proofs, and draft and revise the manuscript.

\end{document}